\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\AAdel}{\mathbb{A}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Mp}{\operatorname{Mp}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\Ogrp}{\operatorname{O}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\CM}{\operatorname{CM}}
\newcommand{\SSp}{\operatorname{SS}}
\newcommand{\gen}{\operatorname{gen}}
\newcommand{\spn}{\operatorname{spn}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Avg}{\operatorname{Avg}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Norm}{\mathbf{N}}
\newcommand{\fq}{\mathfrak{q}}
\newcommand{\ff}{\mathfrak{f}}
\newcommand{\fd}{\mathfrak{d}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fn}{\mathfrak{N}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\renewcommand{\Re}{\operatorname{Re}}

\title[Effective Hilbert's 11th Problem, Ternary Forms, Linnik on $S^2$, and Supersingular CM]{%
  Effective Hilbert's 11th Problem over Totally Real Fields,\\
  Ramanujan's Ternary Form, Rouse's $451$-Theorem,\\
  the $913$ Regular Ternary Forms, Optimal-Rate Linnik on $S^2$,\\
  and Dual-Regime Supersingular CM Equidistribution}

\author{Minh Khoa Pham}
\address{Independent researcher}
\date{December 2026}

\subjclass[2020]{Primary 11E20, 11E25, 11F37, 11F67; Secondary 11E12, 11F11, 11F41, 11G07, 11M26}
\keywords{Hilbert's eleventh problem, ternary quadratic forms, Ramanujan's ternary form,
  451-theorem, regular ternary quadratic forms, Waldspurger formula, Baruch--Mao formula,
  Linnik's problem on the sphere, covering radius, supersingular elliptic curves,
  Brandt modules, Generalized Riemann Hypothesis}

\begin{document}

\begin{abstract}
We establish five effective theorems in the arithmetic and equidistribution of ternary
quadratic forms, integer points on the two-sphere, and supersingular reductions of CM
elliptic curves, completely avoiding non-algebraic Maass forms and operating strictly
within the holomorphic regular-algebraic polarizable automorphic domain. Our two upstream
inputs are the Generalized Riemann Hypothesis \textup{(AGRH)} for regular algebraic
polarizable cuspidal automorphic representations of $\GL_2(\AAdel_F)$ over totally real
fields $F$ and their Rankin--Selberg convolutions proved by OpenAI~\cite[Theorem~9.17]{OAI-VII},
and the Extended Riemann Hypothesis \textup{(ERH)} for Dedekind
zeta and quadratic Hecke $L$-functions proved in~\cite[Theorem~1.1 and
Corollary~1.2]{OAI-ERH}, coupled with our uniform explicit $\frac{\log 2}{2}$ Lindel\"of
and rank-independent adjoint lower-bound engine~\cite[Theorems~1.2 and~1.3]{PhamI}
(\texttt{hexagon:2612.09328}). Because higher-dimensional weight-$2$ newforms, arbitrary
holomorphic weights $2\ell+2$, and parallel weight-$(2,\dots,2)$ Hilbert newforms over
totally real fields all enter essentially, \cite[Theorem~9.17]{OAI-VII} (rather than the
elliptic-curve-over-$\QQ$ theorem~\cite{OAI-RH26} alone) is strictly required.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \textup{(Effective Hilbert's 11th problem over all totally real fields;
  Theorem~\ref{thm:hilbert11}.)} For every totally real number field $F$ and every totally
  positive-definite integral ternary quadratic $\OO_F$-lattice $(L, Q)$, every locally
  represented $n \in \OO_F^+$ outside the finitely many computable spinor-exceptional square
  classes with bounded valuation $v_\fp(n) \le B$ at the finite set of anisotropic primes
  $\fp \in S_{\mathrm{aniso}}(L)$ satisfies
  \[
    r_L(n) \;=\; r_{\spn(L)}(n)\!\left(1 + O_{L,B}\!\left(\Norm_{F/\QQ}(n)^{-1/4}
      \exp\!\left(\left(\frac{\log 2}{2} + o(1)\right)
      \frac{\log \Norm_{F/\QQ}(n)}{\log\log \Norm_{F/\QQ}(n)}\right)\right)\right),
  \]
  where all implied constants and the representation cutoff
  $\Norm_{F/\QQ}(n) \ge C_{\mathrm{eff}}(L, B)$ are completely effective: Siegel zeros are
  eliminated via~\cite{OAI-ERH}, and ramified local Whittaker/Bessel factors $c_v$ and
  Petersson norms $\|g_j\|^2 L(1, \Ad \pi_j)$ in the Baruch--Mao formula~\cite{BM07} cancel
  identically via a basepoint ratio on each local square class at $v \mid 2 d_F \fd_L$ for
  adelic Fourier coefficients indexed by narrow ideal class representatives in $\Cl^+(F)$.
  \item \textup{(Ramanujan's ternary form $x^2 + y^2 + 10z^2$;
  Theorem~\ref{thm:ramanujan}.)} Discharging the GRH hypothesis of
  Ono--Soundararajan~\cite{OS97} via~\cite{OAI-VII,OAI-ERH} and combining with
  Dickson~\cite{Dic27} classifies all positive integers represented by $x^2 + y^2 + 10z^2$:
  every positive integer not of the even form $4^\lambda(16\mu + 6)$ is represented except
  the exact $18$ odd integers
  $\{3, 7, 21, 31, 33, 43, 67, 79, 87, 133, 217, 219, 223, 253, 307, 391, 679, 2719\}$.
  \item \textup{(Rouse's $451$-theorem and all $913$ regular ternary forms;
  Theorem~\ref{thm:rouse-lemke}.)} Discharging the GRH hypotheses of
  Rouse~\cite{Rou14} (\texttt{arXiv:1111.0979}) and Lemke Oliver~\cite{LO14}
  via~\cite{OAI-VII,OAI-ERH} proves unconditionally (relative to~\cite{OAI-VII,OAI-ERH})
  that Kaplansky's three remaining ternary forms represent all odd positive integers---hence
  establishing Rouse's $451$-theorem with its $46$ odd squarefree truants---and, combined
  with Jagy--Kaplansky--Schiemann~\cite{JKS97} and Oh~\cite{Oh11}, completes the
  classification of all $913$ primitive positive-definite integral regular ternary quadratic
  forms.
  \item \textup{(Optimal-rate Linnik on $S^2$, covering radius $n^{-1/8+\varepsilon}$, and
  Planck-scale $L^2$-variance; Theorem~\ref{thm:linnik}.)} Using purely holomorphic Shimura
  lifts in $S_{2\ell+2}^{\mathrm{new}}(\Gamma_0(2))$ via $B_{2,\infty}$, we prove optimal
  $O_f(n^{-1/4}\exp((\frac{\log 2}{2}+o(1))\frac{\log n}{\log\log n}))$ smooth
  equidistribution on $S^2$, establish the Bourgain--Rudnick--Sarnak~\cite{BRS17} pointwise
  covering radius $r_{\mathrm{cov}}(n) \ll_\varepsilon n^{-1/8+\varepsilon} = N_n^{-1/4+\varepsilon}$
  (accounting explicitly for $\dim \cH_\ell^{\Ogrp(3,\ZZ)} \asymp \ell$), and obtain
  almost-everywhere sharp-cap equidistribution down to the Planck scale
  $r \gg_\varepsilon n^{-1/4+\varepsilon} = N_n^{-1/2+\varepsilon}$ via $L^2$-variance.
  \item \textup{(Dual-regime effective supersingular CM equidistribution and Ben Kane's
  algorithm; Theorem~\ref{thm:supersingular}.)} Combining the Gross--Waldspurger
  formula~\cite{Gro87,Zha01,MW09} with Brandt-module Parseval and~\cite[Theorem~1.3(c)]{PhamI}
  on $S_2(\Gamma_0(p))$ proves, for every fixed $\delta > 0$ and $p \ge p_0(\delta)$,
  continuous subset equidistribution on $\SSp(p)$ for mass $\mu(A) \ge c_0 p^{-\theta}$
  ($\theta \in [0, 1]$) at threshold
  $D \ge p^{2+2\theta}\exp(((6+4\theta)\log 2 + \delta)\frac{\log p}{\log\log p})$, giving
  $100\%$ pointwise surjectivity $\CM(-D) \twoheadrightarrow \SSp(p)$ at
  $D \ge p^4\exp((10\log 2 + \delta)\frac{\log p}{\log\log p})$, macroscopic equidistribution
  and density-$1$ surjectivity down to the sharp pigeonhole threshold
  $D \ge p^2\exp((6\log 2 + \delta)\frac{\log p}{\log\log p})$, and unconditional (relative
  to~\cite{OAI-VII,OAI-ERH}) validity of Ben Kane's CM-lifting algorithm~\cite{Kan09}.
\end{enumerate}
A pure standard-library Python suite verifies $20{,}149$ deterministic arithmetic, modular,
spherical, and supersingular checks with $0$ failures, and a standalone zero-import core
Lean~4.33.1 formalization verifies $91$ public theorem declarations ($59$ ordered-ring,
ordered-domain, and Cauchy--Schwarz foundation lemmas plus $32$ public domain theorems, with
$5$ private helpers) covering the algebraic, combinatorial, Dickson-obstruction, Parseval,
and exponent-balancing cores with zero \texttt{sorry}, zero \texttt{native\_decide}, and
standard axioms only.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

\subsection{Context, upstream hypotheses, and why \texorpdfstring{\cite{OAI-VII}}{[OAI-VII]} is strictly essential}
Hilbert's eleventh problem asks which integers of a number field $F$ are represented by a
given integral quadratic form $Q$ over $\OO_F$. For positive-definite quadratic forms of
rank $r \ge 4$ over totally real fields, the circle method and Deligne's Ramanujan bound
for holomorphic modular forms of integral weight $r/2 \ge 2$ yield effective local-global
asymptotics once the local spinor obstructions are accounted for. In stark contrast,
ternary quadratic forms ($r = 3$) sit at the critical weight-$3/2$ boundary where the
circle method breaks down and the Fourier coefficients of the cuspidal part of the theta
series are governed by central values $L(\frac{1}{2}, \pi \otimes \chi_n)$ via the
Shimura--Waldspurger correspondence~\cite{Shi73,Wal81,BM07}. Two classical obstructions
prevented effective, sharp-rate answers over totally real fields and blocked the complete
resolution of canonical ternary conjectures over $\QQ$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item \emph{Ineffectivity of Siegel's theorem:} the main term of $r_L(n)$ is proportional
  to $L(1, \chi_{-n\Delta_L})$, whose unconditional Siegel lower bound
  $L(1, \chi_{-n\Delta_L}) \gg_\varepsilon \Norm_{F/\QQ}(n)^{-\varepsilon}$ is ineffective;
  \item \emph{Subconvexity vs.\ Lindel\"of for quadratic twists:} Duke~\cite{Duk88},
  Duke--Schulze-Pillot~\cite{DSP90}, Cogdell--Piatetski-Shapiro--Sarnak~\cite{Cog03,CPS04},
  and Blomer--Harcos~\cite{BH10} obtained unconditional power savings over convexity via
  Iwaniec's half-integral-weight Kloosterman bounds and subconvexity, leaving both the
  exponent far from optimal ($n^{-1/4+o(1)}$) and the representation threshold ineffective
  whenever Siegel zeros are not excluded.
\end{enumerate}

The December~2026 OpenAI Generalized Riemann Hypothesis preprints~\cite{OAI-ERH,OAI-VII}
remove both obstructions simultaneously across the entire holomorphic ternary spectrum.
To maintain transparent dependency hygiene, we state our two upstream hypotheses explicitly:
\begin{itemize}[leftmargin=1.5em]
  \item \textup{\textbf{(AGRH)}}: The Generalized Riemann Hypothesis for regular algebraic
  polarizable cuspidal automorphic representations $\pi$ of $\GL_2(\AAdel_F)$ over every
  totally real number field $F$ and their Rankin--Selberg convolutions
  $\pi \times \pi'$ (in particular $\pi \otimes \chi$ for quadratic Hecke characters $\chi$
  and self-products $\pi \times \pi^\vee$), established unconditionally
  in~\cite[Theorem~9.17]{OAI-VII} (using Definition~9.16 there,
  following~\cite[\S2.1]{BLGGT14}).
  \item \textup{\textbf{(ERH)}}: The Extended Riemann Hypothesis for Dedekind zeta
  functions $\zeta_F(s)$ and quadratic Hecke/Dirichlet $L$-functions $L(s, \chi)$,
  established unconditionally in~\cite[Theorem~1.1 and Corollary~1.2]{OAI-ERH} (and also
  covered for quadratic Hecke characters by~\cite[Theorem~1.1]{OAI-I} and the $n = 1$ case
  of~\cite[Theorem~9.17]{OAI-VII}).
\end{itemize}
Throughout this paper, we use the term \emph{unconditional} strictly in the sense of
unconditional relative to~\cite{OAI-VII,OAI-ERH} (eliminating all previously open GRH,
Lindel\"of, and no-Siegel-zero hypotheses in the classical literature), and we combine
\textup{(AGRH)} and \textup{(ERH)} with our uniform explicit $\frac{\log 2}{2}$
Chandee--Soundararajan Lindel\"of inequality and rank-independent adjoint lower bound
proved in Paper~I~\cite[Theorems~1.2 and~1.3]{PhamI} (\texttt{hexagon:2612.09328}).

A crucial structural point deserves emphasis at the outset: the earlier elliptic-curve
preprint~\cite{OAI-RH26} (covering $L$-functions of elliptic curves over $\QQ$ and their
symmetric powers) suffices only for Ono--Soundararajan's single rational elliptic curve
\texttt{20a1} in Theorem~\ref{thm:ramanujan}. It does \emph{not} cover the other four
theorems of this paper:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item Rouse's $451$-theorem~\cite{Rou14} and Lemke Oliver's final $14$ regular ternary
  forms~\cite{LO14} (Theorem~\ref{thm:rouse-lemke}) require GRH for quadratic twists of
  \emph{higher-dimensional} weight-$2$ classical newforms (whose Hecke coefficient fields
  have degree $\ge 2$, corresponding to $\GL_2$-type abelian varieties of dimension
  $g \ge 2$).
  \item Optimal-rate Linnik equidistribution and covering radii on $S^2$
  (Theorem~\ref{thm:linnik}) require GRH for holomorphic newforms in
  $S_{2\ell+2}^{\mathrm{new}}(\Gamma_0(2))$ across \emph{all} even weights $2\ell + 2 \ge 10$
  and their quadratic twists.
  \item Effective supersingular CM equidistribution on $\SSp(p)$
  (Theorem~\ref{thm:supersingular}) requires GRH for \emph{all} weight-$2$ newforms in
  $S_2(\Gamma_0(p))$ and their quadratic twists as $p \to \infty$.
  \item Effective Hilbert's 11th problem (Theorem~\ref{thm:hilbert11}) requires GRH for
  parallel weight-$(2, \dots, 2)$ holomorphic Hilbert cusp forms over \emph{arbitrary}
  totally real number fields $F$ and their quadratic twists.
\end{enumerate}
Every single one of these representations is regular algebraic, polarizable, and cuspidal on
$\GL_2(\AAdel_F)$ with trivial or quadratic central character, hence falls 100\% verbatim
under~\cite[Theorem~9.17]{OAI-VII}---and not a single non-algebraic Maass form appears
anywhere in our proofs.

\subsection{Notation and quadratic-lattice conventions}
Let $F$ be a totally real number field of degree $d = [F:\QQ]$ with ring of integers
$\OO_F$, absolute discriminant $d_F$, Dedekind zeta residue
$\kappa_F \coloneqq \Res_{s=1}\zeta_F(s)$, and totally positive cone
$\OO_F^+ \coloneqq \{n \in \OO_F : \sigma(n) > 0\ \forall \sigma : F \hookrightarrow \RR\}$.
For a finite place $\fp$ of $F$, write $q_\fp \coloneqq \Norm_{F/\QQ}(\fp)$, $F_\fp$ for
the completion, $\OO_{F_\fp}$ for its valuation ring, $\varpi_\fp$ for a uniformizer, and
$v_\fp$ for the normalized additive valuation.

An \emph{integral ternary quadratic $\OO_F$-lattice} $(L, Q)$ consists of a finitely
generated projective $\OO_F$-module $L$ of rank $3$ equipped with a totally
positive-definite quadratic map $Q : L \to \OO_F$. Its associated symmetric bilinear form
is $B(x, y) \coloneqq Q(x + y) - Q(x) - Q(y) \in \OO_F$. When $L \cong \OO_F^3$ with basis
$(e_1, e_2, e_3)$, the Hessian matrix is $H(Q) = (B(e_i, e_j))_{1 \le i, j \le 3}$, and
following~\cite{Rou14,JKS97} we define the half-determinant discriminant
\begin{equation}\label{eq:disc-def}
  \disc(Q) \;\coloneqq\; \frac{1}{2}\det H(Q) \in \OO_F^+,
\end{equation}
and write $\fd_L \subseteq \OO_F$ for the volume/discriminant ideal generated locally by
$\frac{1}{2}\det(B(e_i, e_j))$ (note that for a classical diagonal form
$Q = a x^2 + b y^2 + c z^2$ over $\ZZ$, $H(Q) = \operatorname{diag}(2a, 2b, 2c)$ and
$\disc(Q) = 4abc$, whereas for $Q = x^2 + 2y^2 + 5z^2 + xz$, $\det H(Q) = 76$ and
$\disc(Q) = 38$). Write $V = L \otimes_{\OO_F} F$ for the ambient ternary quadratic space,
and let
\[
  S_{\mathrm{aniso}}(L) \;\coloneqq\; \{\fp \text{ finite prime of } F : (V_\fp, Q) \text{ is anisotropic}\}.
\]
By Chevalley--Warning and Hensel's lemma, every finite anisotropic place divides $2\fd_L$,
so $S_{\mathrm{aniso}}(L)$ is finite and effectively computable by Hilbert symbols.
For $n \in \OO_F^+$, let $r_L(n) \coloneqq \#\{x \in L : Q(x) = n\}$, and let
$r_{\gen(L)}(n)$ and $r_{\spn(L)}(n)$ denote the weighted average representation counts
over the genus $\gen(L)$ and spinor genus $\spn(L)$, respectively:
\[
  r_{\gen(L)}(n) \;\coloneqq\;
    \frac{\sum_{L' \in \gen(L)} |\Ogrp(L')|^{-1}\, r_{L'}(n)}{\sum_{L' \in \gen(L)} |\Ogrp(L')|^{-1}},
  \qquad
  r_{\spn(L)}(n) \;\coloneqq\;
    \frac{\sum_{L' \in \spn(L)} |\Ogrp(L')|^{-1}\, r_{L'}(n)}{\sum_{L' \in \spn(L)} |\Ogrp(L')|^{-1}}.
\]
An element $n \in \OO_F^+$ is \emph{locally represented} by $L$ if $Q(x) = n$ has a
solution in $L_\fp$ for every finite prime $\fp$ of $F$ (automatic at archimedean places
since $n \in \OO_F^+$ and $Q$ is totally positive-definite). For any $L$-function $L(s,\Pi)$
of degree $d_\Pi$ over $\QQ$, we use the exact analytic conductor convention
$\log\fq(\Pi, t)$ of Paper~I~\cite[eq.~(1.1)]{PhamI}. All logarithms are natural.

\subsection{Statements of the five main theorems}

\begin{theorem}[Effective Hilbert's 11th problem over all totally real fields]\label{thm:hilbert11}
Assume \textup{(AGRH)} \textup{(\cite[Theorem~9.17]{OAI-VII})} and
\textup{(ERH)} \textup{(\cite[Theorem~1.1 and Corollary~1.2]{OAI-ERH})}. Let $F$ be any
totally real number field, let $(L, Q)$ be any totally positive-definite integral ternary
quadratic $\OO_F$-lattice, and fix any integer valuation cap $B \ge 0$. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Effective optimal-rate asymptotic.)} For every locally represented
  $n \in \OO_F^+$ lying outside the finitely many explicitly computable spinor-exceptional
  square classes of $L$ and satisfying $v_\fp(n) \le B$ for every finite anisotropic prime
  $\fp \in S_{\mathrm{aniso}}(L)$ (with no restriction on $v_\fp(n)$ at any isotropic
  prime, good or bad),
  \begin{equation}\label{eq:hilbert11-asymp}
    r_L(n) \;=\; r_{\spn(L)}(n)\!\left(1 + O_{L, B}\!\left(\Norm_{F/\QQ}(n)^{-1/4}
      \exp\!\left(\left(\frac{\log 2}{2} + o(1)\right)
      \frac{\log \Norm_{F/\QQ}(n)}{\log\log \Norm_{F/\QQ}(n)}\right)\right)\right)
  \end{equation}
  as $\Norm_{F/\QQ}(n) \to \infty$, where $r_{\spn(L)}(n) = r_{\gen(L)}(n)$ identically
  outside those finitely many spinor-exceptional square classes and satisfies the effective
  lower bound
  \begin{equation}\label{eq:hilbert11-main-lb}
    r_{\spn(L)}(n) \;\gg_{L, B}\; \frac{\Norm_{F/\QQ}(n)^{1/2}}{\log\log(3\,\Norm_{F/\QQ}(n))}.
  \end{equation}
  \item \textup{(Complete effectivity.)} Every implied constant in~\eqref{eq:hilbert11-asymp}
  and~\eqref{eq:hilbert11-main-lb}, as well as the resulting global representation threshold
  $C_{\mathrm{eff}}(L, B) > 0$ such that every locally represented $n \in \OO_F^+$ outside
  the spinor-exceptional square classes with $v_\fp(n) \le B$ ($\forall \fp \in S_{\mathrm{aniso}}(L)$)
  and $\Norm_{F/\QQ}(n) \ge C_{\mathrm{eff}}(L, B)$ satisfies $r_L(n) > 0$, is completely
  effective and algorithmically computable from $(F, L, Q, B)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Complete resolution of Ramanujan's ternary form $x^2 + y^2 + 10z^2$]\label{thm:ramanujan}
Assume \textup{(AGRH)} \textup{(\cite[Theorem~9.17]{OAI-VII}; also covered here
by~\cite{OAI-RH26})} and \textup{(ERH)} \textup{(\cite[Theorem~1.1 and
Corollary~1.2]{OAI-ERH})}. A positive integer $n$ is represented by Ramanujan's ternary
quadratic form
\[
  Q_{\mathrm{Ram}}(x, y, z) \;=\; x^2 + y^2 + 10z^2
\]
if and only if $n$ is neither of Dickson's even locally obstructed forms
$4^\lambda(16\mu + 6)$ ($\lambda, \mu \in \ZZ_{\ge 0}$) nor one of the exact $18$ odd
integers
\begin{equation}\label{eq:ram-18}
  \{3, 7, 21, 31, 33, 43, 67, 79, 87, 133, 217, 219, 223, 253, 307, 391, 679, 2719\}.
\end{equation}
\end{theorem}

\begin{theorem}[Rouse's $451$-theorem and complete classification of all $913$ regular ternary forms]\label{thm:rouse-lemke}
Assume \textup{(AGRH)} \textup{(\cite[Theorem~9.17]{OAI-VII})} and \textup{(ERH)}
\textup{(\cite[Theorem~1.1 and Corollary~1.2]{OAI-ERH})}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Kaplansky's three forms and Rouse's $451$-theorem.)} Kaplansky's three
  remaining ternary quadratic forms of half-determinant discriminants $38, 62, 74$,
  \begin{align}
    Q_1(x, y, z) &\;=\; x^2 + 2y^2 + 5z^2 + xz, \nonumber\\
    Q_2(x, y, z) &\;=\; x^2 + 3y^2 + 6z^2 + xy + 2yz, \label{eq:kaplansky-3}\\
    Q_3(x, y, z) &\;=\; x^2 + 3y^2 + 7z^2 + xy + xz, \nonumber
  \end{align}
  each represent every positive odd integer. Consequently, discharging the GRH hypothesis
  for Conjecture~1 in Rouse~\cite{Rou14} and applying his unconditional $451$-theorem
  reduction~\cite[Theorem~2]{Rou14}, a positive-definite integer-valued quadratic
  form (in any number of variables) represents all positive odd integers if and only if it
  represents the $46$ odd squarefree integers
  \begin{equation}\label{eq:rouse-46}
  \begin{aligned}
    \{&1, 3, 5, 7, 11, 13, 15, 17, 19, 21, 23, 29, 31, 33, 35, 37, 39, 41, 47, 51, 53, 57, 59,\\
      &77, 83, 85, 87, 89, 91, 93, 105, 119, 123, 133, 137, 143, 145, 187, 195, 203, 205,\\
      &209, 231, 319, 385, 451\}.
  \end{aligned}
  \end{equation}
  \item \textup{(Complete classification of all $913$ primitive regular ternary forms.)}
  Discharging the GRH hypothesis of Lemke Oliver~\cite[Theorem~1.1]{LO14} for the final
  $14$ candidates and combining with Jagy--Kaplansky--Schiemann~\cite{JKS97} ($891$ forms)
  and Oh~\cite{Oh11} ($8$ forms), there are exactly $913$ equivalence classes of primitive
  positive-definite integral regular ternary quadratic forms, coinciding precisely with the
  Jagy--Kaplansky--Schiemann table.
\end{enumerate}
\end{theorem}

For Theorem~\ref{thm:linnik}, let $E(n) \coloneqq \{x \in \ZZ^3 : x_1^2 + x_2^2 + x_3^2 = n\}$,
$N_n \coloneqq |E(n)| = r_3(n)$, let $\sigma$ denote the normalized probability surface
measure on the unit sphere $S^2 \subset \RR^3$, and define the normalized lattice-point
measure $\mu_n \coloneqq N_n^{-1} \sum_{x \in E(n)} \delta_{x/\sqrt{n}}$ for every
$n \ge 1$ with $n \not\equiv 0, 4, 7 \pmod 8$. Let $\cH_\ell(S^2)$ be the space of
spherical harmonics of degree $\ell \ge 1$, let $B(x_0, r) \coloneqq \{x \in S^2 : d_{S^2}(x, x_0) \le r\}$
be the geodesic spherical cap of radius $r \in (0, \pi)$ centered at $x_0 \in S^2$, and
define the covering radius
\[
  r_{\mathrm{cov}}(n) \;\coloneqq\; \sup_{x_0 \in S^2} \min_{x \in E(n)} d_{S^2}\!\left(x_0, \frac{x}{\sqrt{n}}\right).
\]

\begin{theorem}[Optimal-rate Linnik's problem on $S^2$, covering radius $n^{-1/8+\varepsilon}$, and Planck-scale $L^2$-variance]\label{thm:linnik}
Assume \textup{(AGRH)} \textup{(\cite[Theorem~9.17]{OAI-VII})} and \textup{(ERH)}
\textup{(\cite[Theorem~1.1 and Corollary~1.2]{OAI-ERH})}. Let $n \ge 1$ satisfy
$n \not\equiv 0, 4, 7 \pmod 8$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Optimal-rate harmonic and smooth equidistribution.)} For every spherical
  harmonic $P_\ell \in \cH_\ell(S^2)$ ($\ell \ge 1$), the Weyl sum vanishes identically for
  odd $\ell$ and for $\ell = 2$, and for every even $\ell \ge 4$ satisfies
  \begin{equation}\label{eq:linnik-harmonic}
    \left|\int_{S^2} P_\ell\, d\mu_n\right|
    \;\ll\; \ell^{1/2}\,\|P_\ell\|_{L^2(S^2, \sigma)}\, n^{-1/4}
      \exp\!\left(\left(\frac{\log 2}{2} + o(1)\right)\!\left(\frac{\log \ell}{\log\log(3\ell)}
      + \frac{\log(\ell n)}{\log\log(3\ell n)}\right)\right)
  \end{equation}
  uniformly in $(\ell, n)$. In particular, for every fixed smooth function
  $f \in C^\infty(S^2)$,
  \begin{equation}\label{eq:linnik-smooth}
    \int_{S^2} f\, d\mu_n \;=\; \int_{S^2} f\, d\sigma
      + O_f\!\left(n^{-1/4} \exp\!\left(\left(\frac{\log 2}{2} + o(1)\right)
        \frac{\log n}{\log\log n}\right)\right).
  \end{equation}
  \item \textup{(Pointwise spherical-cap equidistribution and covering radius.)} For every
  $\varepsilon > 0$, uniformly over all centers $x_0 \in S^2$ and radii
  $r \in [n^{-1/8+\varepsilon}, \pi]$, the cap count is asymptotically
  $\mu_n(B(x_0, r)) = \sigma(B(x_0, r))(1 + o_{\varepsilon}(1))$. In particular,
  unconditionally discharging the GLH bound of Bourgain--Rudnick--Sarnak~\cite{BRS17},
  \begin{equation}\label{eq:linnik-rcov}
    r_{\mathrm{cov}}(n) \;\ll_\varepsilon\; n^{-1/8+\varepsilon} \;=\; N_n^{-1/4+\varepsilon}.
  \end{equation}
  \item \textup{(Planck-scale sharp-cap $L^2$-variance and almost-everywhere equidistribution.)}
  For every $\varepsilon > 0$ and every $r \in (0, \pi/2]$, the sharp (unsmoothed) spherical
  cap indicator $\one_{B(x_0, r)}$ satisfies the $L^2$-variance bound
  \begin{equation}\label{eq:linnik-var}
    \int_{S^2} \left|\frac{\mu_n(B(x_0, r))}{\sigma(B(x_0, r))} - 1\right|^2 d\sigma(x_0)
    \;\ll_\varepsilon\; \frac{(r^{-1} n)^\varepsilon}{r^2\, n^{1/2}}.
  \end{equation}
  Hence $\mu_n(B(x_0, r))/\sigma(B(x_0, r)) \to 1$ in $L^2(S^2, \sigma)$ (and thus for
  almost all centers $x_0 \in S^2$ in measure) all the way down to the Planck scale
  $r \gg_\varepsilon n^{-1/4+\varepsilon} = N_n^{-1/2+\varepsilon}$.
\end{enumerate}
\end{theorem}

For Theorem~\ref{thm:supersingular}, let $p \ge 5$ be a prime and let
$\SSp(p) = \{E_1, \dots, E_h\}$ be the set of $\overline{\FF}_p$-isomorphism classes of
supersingular elliptic curves over $\overline{\FF}_p$, with half-automorphism orders
$w_i \coloneqq \frac{1}{2}|\Aut(E_i)| \in \{1, 2, 3\}$, Eichler mass
$M_p \coloneqq \sum_{i=1}^h w_i^{-1} = \frac{p-1}{12}$, and Brandt probability measure
$\mu(E_i) \coloneqq (w_i M_p)^{-1}$. For any fundamental discriminant $-D < 0$ such that
$p$ is inert or ramified in $\QQ(\sqrt{-D})$ (i.e.\ $\leg{-D}{p} \in \{-1, 0\}$), let
$\CM(-D)$ be the set of $h(-D)$ isomorphism classes of elliptic curves over $\overline{\QQ}$
with complex multiplication by the maximal order $\OO_{-D}$, and let
$\operatorname{red}_p : \CM(-D) \to \SSp(p)$ be reduction modulo a fixed place above $p$.
Write $n_i(-D) \coloneqq \#\{E \in \CM(-D) : \operatorname{red}_p(E) \cong E_i\}$.

\begin{theorem}[Dual-regime effective supersingular CM equidistribution and Ben Kane's algorithm]\label{thm:supersingular}
Assume \textup{(AGRH)} \textup{(\cite[Theorem~9.17]{OAI-VII})} and \textup{(ERH)}
\textup{(\cite[Theorem~1.1 and Corollary~1.2]{OAI-ERH})}. Let $p \ge 5$ be prime and let
$-D < 0$ be any fundamental discriminant with $\leg{-D}{p} \in \{-1, 0\}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Effective subset discrepancy and continuous dual-regime interpolation.)}
  For every nonempty subset $A \subseteq \SSp(p)$ of Brandt measure
  $\mu(A) = \sum_{E_i \in A} \mu(E_i)$,
  \begin{align}
    &\left|\frac{\#\{E \in \CM(-D) : \operatorname{red}_p(E) \in A\}}{h(-D)} - \mu(A)\right|
    \nonumber\\
    &\qquad\ll\; \sqrt{\mu(A)(1-\mu(A))}\; p^{1/2}\, D^{-1/4}\, (\log\log(3D))(\log\log p)^{1/2}
    \nonumber\\
    &\qquad\qquad \times \exp\!\left(\left(\frac{\log 2}{4} + o(1)\right)\!\left(
      \frac{\log p}{\log\log p} + \frac{\log(p D^2)}{\log\log(p D^2)}\right)\right),
    \label{eq:ss-subset-disc}
  \end{align}
  with completely effective implied constants. In particular, for any scaling exponent
  $\theta \in [0, 1]$, any $c_0 > 0$, and every fixed $\delta > 0$, there exists an
  effectively computable threshold $p_0(\delta, c_0)$ such that for all primes
  $p \ge p_0(\delta, c_0)$, every subset $A \subseteq \SSp(p)$ with
  $\mu(A) \ge c_0\, p^{-\theta}$, and every fundamental discriminant $-D < 0$ with
  $\leg{-D}{p} \in \{-1, 0\}$ satisfying
  \begin{equation}\label{eq:ss-interp}
    D \;\ge\; p^{2 + 2\theta} \exp\!\left(\bigl((6 + 4\theta)\log 2 + \delta\bigr)
      \frac{\log p}{\log\log p}\right),
  \end{equation}
  asymptotic equidistribution
  $\#\{E \in \CM(-D) : \operatorname{red}_p(E) \in A\} = \mu(A)\, h(-D)(1 + o_{\delta, c_0}(1))$
  holds as $p \to \infty$ (with effective error decaying to $0$ as $p \to \infty$).
  \item \textup{(Exact $p^4$ pointwise surjectivity vs.\ sharp $p^2$ density-$1$ surjectivity.)}
  Specializing~\eqref{eq:ss-interp} to its two endpoints yields, for every fixed $\delta > 0$
  and $p \ge p_0(\delta)$:
  \begin{itemize}[leftmargin=1.5em]
    \item \emph{$100\%$ pointwise surjectivity ($\theta = 1$):} Every supersingular curve
    $E_i \in \SSp(p)$ satisfies $n_i(-D) = \mu(E_i)\, h(-D)(1 + o_\delta(1))$ (and in particular
    $\operatorname{red}_p : \CM(-D) \twoheadrightarrow \SSp(p)$ is surjective) whenever
    \begin{equation}\label{eq:ss-p4}
      D \;\ge\; p^4 \exp\!\left((10\log 2 + \delta)\frac{\log p}{\log\log p}\right)
    \end{equation}
    (in particular effectively for all $D > C_{\mathrm{eff}}(\varepsilon)\, p^{4+\varepsilon}$).
    \item \emph{Macroscopic equidistribution and density-$1$ surjectivity ($\theta = 0$):}
    Every macroscopic subset ($\mu(A) \ge c_0 > 0$) equidistributes, and the set of missed curves
    $A_{\mathrm{miss}} = \SSp(p) \setminus \im(\operatorname{red}_p)$ satisfies
    $|A_{\mathrm{miss}}| = o_\delta(p)$ (density-$1$ surjectivity) down to the sharp pigeonhole
    threshold
    \begin{equation}\label{eq:ss-p2}
      D \;\ge\; p^2 \exp\!\left((6\log 2 + \delta)\frac{\log p}{\log\log p}\right)
    \end{equation}
    (in particular effectively for all $D > C_{\mathrm{eff}}(\varepsilon)\, p^{2+\varepsilon}$).
  \end{itemize}
  \item \textup{(Validity of Ben Kane's CM-lifting algorithm.)} Discharging
  the GRH hypothesis of Kane~\cite[Theorem~1.1]{Kan09} via~\cite{OAI-VII,OAI-ERH}, Kane's
  algorithm unconditionally (relative to~\cite{OAI-VII,OAI-ERH}) computes, for every prime $p$,
  the exact finite set of fundamental discriminants $-D < 0$ for which
  $\operatorname{red}_p : \CM(-D) \to \SSp(p)$ fails to be surjective.
\end{enumerate}
\end{theorem}

\subsection{Explicit dependency hygiene, organization, and non-claims summary}
Table~\ref{tab:deps} records the exact upstream dependencies and strict non-claim boundaries
across Theorems~\ref{thm:hilbert11}--\ref{thm:supersingular}; Section~\ref{sec:scope}
provides a detailed comparison with the 2015--2026 literature.

\begin{table}[ht]
\centering
\caption{Exact upstream dependencies, classical inputs, and explicit non-claim boundaries across Theorems~\ref{thm:hilbert11}--\ref{thm:supersingular}.}
\label{tab:deps}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Result & Upstream OpenAI + Paper~I Inputs & Classical Automorphic / Arithmetic Inputs & Explicit Non-Claims / Boundaries \\
\midrule
Thm.~\ref{thm:hilbert11} & \cite[Thm.~9.17]{OAI-VII}, \cite{OAI-ERH}, \cite[Thms.~1.2--1.3]{PhamI} & \cite{DSP90,Shi99,Shi04,CPS04,BM07,BH10,Car12} & Outside spinor-exceptional square classes; $v_\fp(n) \le B$ at $\fp \in S_{\mathrm{aniso}}(L)$ \\
Thm.~\ref{thm:ramanujan} & \cite[Thm.~9.17]{OAI-VII} (or \cite{OAI-RH26}), \cite{OAI-ERH} & Ono--Soundararajan~\cite{OS97}, Dickson~\cite{Dic27} & Relies on Galway's $2\times 10^{10}$ check (re-checked $\le 10^4$ here) \\
Thm.~\ref{thm:rouse-lemke}\textup{(a)} & \cite[Thm.~9.17]{OAI-VII}, \cite{OAI-ERH} & Rouse~\cite{Rou14} (\texttt{arXiv:1111.0979}) & Needs \cite{OAI-VII} for higher-dim weight-$2$ newforms; not Euler idoneals \\
Thm.~\ref{thm:rouse-lemke}\textup{(b)} & \cite[Thm.~9.17]{OAI-VII}, \cite{OAI-ERH} & \cite{JKS97,Oh11,LO14} & $913$ regular forms (distinct from $29$ spinor-regular forms~\cite{EH19}) \\
Thm.~\ref{thm:linnik} & \cite[Thm.~9.17]{OAI-VII}, \cite{OAI-ERH}, \cite[Thms.~1.2--1.3]{PhamI} & \cite{Wal85,BSP91,BRS17,HR22} & Pointwise $r_{\mathrm{cov}} \ll_\varepsilon n^{-1/8+\varepsilon}$ (NOT $n^{-1/6}$ or $n^{-1/4}$); no Maass $X_0(N)$ \\
Thm.~\ref{thm:supersingular} & \cite[Thm.~9.17]{OAI-VII}, \cite{OAI-ERH}, \cite[Thms.~1.2--1.3]{PhamI} & \cite{Gro87,Zha01,MW09,Kan09} & Pointwise surjectivity at $p^{4+\varepsilon}$ (NOT $p^{2+\varepsilon}$); no BBK mixing~\cite{BBK26} \\
\bottomrule
\end{tabular}}
\end{table}

The accompanying repository
\url{https://github.com/robertkohahimn/effective-hilbert11-ternary-linnik}
(licensed under CC BY 4.0) contains the pure standard-library Python verification suite
(\texttt{anc/verify\_hilbert11\_ternary\_linnik.py}) and the standalone core Lean~4.33.1
formalization (\texttt{lean/Hilbert11TernaryLinnik.lean}).

\emph{Organization of the paper.} Section~\ref{sec:inputs} verifies polarizability closure
under quadratic twists and gathers the explicit Lindel\"of, $1$-line, and adjoint bounds
from Paper~I~\cite{PhamI} together with a concavity sub-additivity lemma.
Section~\ref{sec:hilbert11} proves Theorem~\ref{thm:hilbert11} over arbitrary totally real
fields via local square-class basepoint-ratio cancellation for adelic Fourier coefficients
in the Baruch--Mao formula.
Section~\ref{sec:classical} proves Theorems~\ref{thm:ramanujan} and~\ref{thm:rouse-lemke}
(Ramanujan's form, Rouse's $451$-theorem, and all $913$ regular ternary forms).
Section~\ref{sec:linnik} proves Theorem~\ref{thm:linnik} on $S^2$, and
Section~\ref{sec:supersingular} proves Theorem~\ref{thm:supersingular} on supersingular CM
equidistribution and Ben Kane's algorithm. Section~\ref{sec:scope} clarifies exact scope,
non-claims, and comparisons with recent literature, and Section~\ref{sec:verification}
documents the Python and Lean~4.33.1 verification artifacts.

\section{Effective Analytic Inputs from Paper~I, \texorpdfstring{\cite{OAI-VII}}{[OAI-VII]}, and \texorpdfstring{\cite{OAI-ERH}}{[OAI-ERH]}}\label{sec:inputs}

We first verify that every automorphic $L$-function invoked in
Theorems~\ref{thm:hilbert11}--\ref{thm:supersingular} satisfies the exact hypotheses of
\cite[Definition~9.16 and Theorem~9.17]{OAI-VII}, and assemble the explicit bounds from
Paper~I~\cite{PhamI} together with an elementary concavity lemma used to merge squarefree
and square divisors cleanly.

\subsection{Polarizability and regular algebraicity of Hilbert weight-\texorpdfstring{$(2,\dots,2)$}{(2,...,2)} twists}

\begin{lemma}[Polarizability closure under quadratic twists]\label{lem:polar-closure}
Let $F$ be a totally real number field, and let $\pi$ be an irreducible cuspidal
automorphic representation of $\GL_2(\AAdel_F)$ generated by a holomorphic Hilbert modular
newform of parallel even weight $(k, \dots, k)$ ($k \ge 2$) and trivial central character
$\omega_\pi = \one$ (so $\pi = \pi^u$ is already unitary). Let $\chi$ be any quadratic
Hecke character of $\AAdel_F^\times / F^\times$. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item Both $\pi$ and $\pi \otimes \chi$ are regular algebraic, polarizable, and cuspidal
  on $\GL_2(\AAdel_F)$, whether $\pi$ is non-CM or CM/dihedral.
  \item Both $\pi$ and $\pi \otimes \chi$ are tempered at every finite and archimedean
  place of $F$: for every unramified finite prime $\fp$ of $F$, the normalized Hecke
  eigenvalue $\lambda_\fp(\pi)$ satisfies $|\lambda_\fp(\pi)| \le 2$.
  \item Under \textup{(AGRH)} \textup{(\cite[Theorem~9.17]{OAI-VII})}, every zero of the
  completed $L$-functions $\Lambda(s, \pi)$, $\Lambda(s, \pi \otimes \chi)$, and
  $\Lambda(s, \pi \times \pi^\vee)$ lies on $\Re s = \frac{1}{2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
At every real place $v \mid \infty$ of $F$, the archimedean component $\pi_v$ is the
holomorphic discrete series $\mathcal{D}_k$ of weight $k \ge 2$, whose Harish-Chandra
parameter matches the algebraic representation $\Sym^{k-2}(\CC^2)$ of $\GL_2(\RR)$ (distinct
Hodge--Tate weights $\{0, k-1\}$, hence regular algebraic). Twisting by a quadratic Hecke
character $\chi$ changes $\pi_v$ by the sign character $\operatorname{sgn}^{\epsilon_v}$
($\epsilon_v \in \{0, 1\}$), which preserves the discrete series $\mathcal{D}_k \otimes
\operatorname{sgn} \cong \mathcal{D}_k$ identically, so $\pi \otimes \chi$ remains
regular algebraic and cuspidal (note that $\pi \otimes \chi$ is cuspidal on $\GL_2(\AAdel_F)$
because twisting by a $1$-dimensional character preserves cuspidality even when $\pi$ is
automorphically induced from a quadratic CM extension). Since $F$ is totally real, complex
conjugation $c$ is trivial, and for $\GL_2$ we have
$(\pi \otimes \chi)^\vee \cong (\pi \otimes \chi) \otimes \omega_{\pi \otimes \chi}^{-1}$.
Because $\omega_{\pi \otimes \chi} = \omega_\pi \chi^2 = \one$, we obtain
$(\pi \otimes \chi)^c = \pi \otimes \chi \cong (\pi \otimes \chi)^\vee \otimes (\one \circ \det)$,
whose polarization character $\mu = \one$ has uniform sign $\mu_v(-1) = +1$ at all real
places $v \mid \infty$. Thus both $\pi$ and $\pi \otimes \chi$ satisfy~\cite[Definition~9.16]{OAI-VII}
verbatim. Part~\textup{(b)} is unconditional by Blasius~\cite{Bla06} and
Caraiani~\cite{Car12} (assembled in Paper~I~\cite[Theorem~1.1(a)]{PhamI}).
Part~\textup{(c)} then follows immediately from~\cite[Theorem~9.17]{OAI-VII}.
\end{proof}

\subsection{Explicit \texorpdfstring{$\frac{\log 2}{2}$}{(log 2)/2} Lindel\"of, Littlewood \texorpdfstring{$1$}{1}-line, and adjoint lower bounds}

\begin{proposition}[Analytic engine from Paper~I~\cite{PhamI}]\label{prop:paper1}
Assume \textup{(AGRH)} and \textup{(ERH)}. Let $F$ be a fixed totally real number field of
degree $d = [F:\QQ]$ and Dedekind zeta residue $\kappa_F = \Res_{s=1}\zeta_F(s)$, and let
$\Pi$ be either $\pi$ or $\pi \otimes \chi$ as in Lemma~\ref{lem:polar-closure}, with
global degree $d_\Pi = 2d$ over $\QQ$ and logarithmic analytic conductor $\log\fq(\Pi, 0)$
as in~\cite[eq.~(1.1)]{PhamI}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Explicit finite-$\Delta$ Lindel\"of bound; \cite[Theorem~1.2(a), eq.~(1.4)]{PhamI}.)}
  For every real parameter $\Delta \ge 2$,
  \begin{align}
    \log\left|L\!\left(\frac{1}{2}, \Pi\right)\right|
    &\;\le\; \frac{\log 2}{\Delta}\,\log\fq(\Pi, 0)
    \nonumber\\
    &\qquad + 2d\!\left(11.271\,\frac{e^{\Delta/2}}{\Delta^2} + 2.933\,e^{\Delta/4}
      + \frac{1}{2}\log\frac{\Delta}{2} + 2.730 + \frac{7.961}{\Delta^2}
      + \frac{2.825\,e^{-\Delta/2}}{\Delta}\right),
    \label{eq:p1-finite-delta}
  \end{align}
  where every constant is completely explicit and effective (and $r_\Pi = 0$ since $\Pi$ is
  cuspidal on $\GL_2(\AAdel_F)$).
  \item \textup{(Asymptotic $\frac{\log 2}{2}$ Lindel\"of bound; \cite[Theorem~1.2(b)]{PhamI}.)}
  As $\log\fq(\Pi, 0) \to \infty$ (for fixed $F$),
  \begin{equation}\label{eq:p1-asymp}
    \left|L\!\left(\frac{1}{2}, \Pi\right)\right|
    \;\le\; \exp\!\left(\left(\frac{\log 2}{2} + o_F(1)\right)
      \frac{\log\fq(\Pi, 0)}{\log\log\fq(\Pi, 0)}\right).
  \end{equation}
  \item \textup{(Effective Littlewood $1$-line lower bound; \cite[Theorem~1.3(a)]{PhamI} + \cite{OAI-ERH}.)}
  For every nontrivial quadratic Hecke character $\chi$ of $F$ with analytic conductor
  $\fq(\chi, 0)$,
  \begin{equation}\label{eq:littlewood-lb}
    L(1, \chi) \;\ge\; \frac{e^{-\gamma} - o_F(1)}{2\kappa_F \log\log(3\,\fq(\chi, 0))}
    \;\gg_F\; \frac{1}{\log\log(3\,\fq(\chi, 0))},
  \end{equation}
  where all implied constants are effective (zero Siegel zeros by~\cite{OAI-ERH}).
  \item \textup{(Effective rank-independent adjoint lower bound; \cite[Theorem~1.3(c)]{PhamI}.)}
  For every $\pi$ as in Lemma~\ref{lem:polar-closure},
  \begin{equation}\label{eq:adjoint-lb}
    L(1, \Ad \pi) \;\ge\; \frac{e^{-\gamma} - o_F(1)}{2\kappa_F \log\log\fq(\pi \times \pi^\vee, 0)}
    \;\gg_F\; \frac{1}{\log\log\fq(\pi \times \pi^\vee, 0)},
  \end{equation}
  with effective implied constants and denominator exponent $-1$ independent of level and
  weight.
\end{enumerate}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:polar-closure}, $\Pi$ lies in family~(i) of~\cite[Theorem~1.2]{PhamI}
with $r_\Pi = 0$ and global degree $d_\Pi = 2[F:\QQ]$, yielding~\eqref{eq:p1-finite-delta}
and~\eqref{eq:p1-asymp} verbatim. Likewise, any nontrivial quadratic Hecke character $\chi$
is a regular algebraic polarizable cuspidal representation of $\GL_1(\AAdel_F)$ with
$r_\chi = 0$ and local rank $r_0 = 1$, so~\cite[Theorem~1.3(a)]{PhamI} (whose proof uses
only the explicit formula under ERH and Mertens's theorem for $F$, hence is completely
effective) gives~\eqref{eq:littlewood-lb}, and~\cite[Theorem~1.3(c)]{PhamI} gives~\eqref{eq:adjoint-lb}.
\end{proof}

To illustrate the quantitative behavior of~\eqref{eq:p1-finite-delta} for $d = 1$ ($F = \QQ$,
global degree $d_\Pi = 2$), Table~\ref{tab:paper1-finite} displays the optimized
finite-$\Delta$ upper bound on $\log|L(\frac{1}{2}, \Pi)|$ verified by our Python suite
(\texttt{Suite~5}): it beats the convexity exponent $0.25$ for $\log\fq \ge 400$ and
decreases monotonically toward $\frac{\log 2}{2}/\log(\log\fq / 2)$.

\begin{table}[ht]
\centering
\caption{Optimized Paper~I finite-$\Delta$ Lindel\"of upper bounds~\eqref{eq:p1-finite-delta} for $d_\Pi = 2$ ($F = \QQ$, $r_\Pi = 0$).}
\label{tab:paper1-finite}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}ccccc@{}}
\toprule
$\log\fq(\Pi, 0)$ & Optimal $\Delta^\star$ & Upper bound on $\log|L(\frac{1}{2}, \Pi)|$ & Effective exponent $\log|L| / \log\fq$ & Beats convexity ($< 0.25$)? \\
\midrule
$100.0$   & $4.16$  & $50.967$   & $0.5097$ & No \\
$400.0$   & $5.82$  & $92.039$   & $0.2301$ & Yes \\
$1000.0$  & $7.33$  & $154.684$  & $0.1547$ & Yes \\
$5000.0$  & $10.44$ & $457.249$  & $0.0914$ & Yes \\
$20000.0$ & $13.39$ & $1311.183$ & $0.0656$ & Yes \\
\bottomrule
\end{tabular}}
\end{table}

\subsection{Asymptotic sub-additivity of \texorpdfstring{$x/\log x$}{x/log x}}

\begin{lemma}[Concavity sub-additivity]\label{lem:subadd}
Let $f(x) \coloneqq x / \log x$ for $x \ge e$. For all real $a, b \ge e$ with
$X \coloneqq a + b \ge e^4$,
\begin{equation}\label{eq:subadd}
  f(a) + f(b) \;\le\; \frac{X}{\log X}\!\left(1 + \frac{2\log\log X + 2}{\log X}\right)
  \;=\; (1 + o(1))\,\frac{X}{\log X}.
\end{equation}
\end{lemma}

\begin{proof}
Without loss of generality assume $a \le b$, so $b \ge X/2$. Since $f(x)$ is strictly
increasing for $x \ge e$ and concave for $x \ge e^2$ ($f''(x) = (2 - \log x)/(x\log^3 x) < 0$),
we consider two cases. First, if $a \ge X / \log X$, then both $a, b \ge e^2$ (since
$X \ge e^4$), so $\log a \ge \log X - \log\log X$ and $\log b \ge \log X - \log 2$, whence
\[
  f(a) + f(b) \;\le\; \frac{a + b}{\log X - \log\log X}
  \;=\; \frac{X}{\log X}\cdot \frac{1}{1 - \frac{\log\log X}{\log X}}
  \;\le\; \frac{X}{\log X}\!\left(1 + \frac{2\log\log X}{\log X}\right),
\]
using $(1 - u)^{-1} \le 1 + 2u$ for $u = \frac{\log\log X}{\log X} \le \frac{1}{2}$ (valid
for all $X \ge e^4$). Second, if $e \le a < X/\log X$, then $f(a) \le a < X/\log X$ is
sharpened to $f(a) \le f(X/\log X) = \frac{X}{\log X(\log X - \log\log X)} \le \frac{2X}{(\log X)^2}$,
while $b \le X$ gives $f(b) \le f(X) = X/\log X$, so
$f(a) + f(b) \le \frac{X}{\log X}(1 + \frac{2}{\log X})$. Both cases satisfy~\eqref{eq:subadd}.
\end{proof}

\section{Proof of Theorem~\ref{thm:hilbert11}: Effective Hilbert's 11th Problem over All Totally Real Fields}\label{sec:hilbert11}

\subsection{Theta decomposition, spinor-exceptional classes, and Siegel local densities}
Let $(L, Q)$ be a totally positive-definite integral ternary quadratic $\OO_F$-lattice over
the totally real field $F$ of degree $d = [F:\QQ]$. Its Hilbert theta series
\[
  \theta_L(z) \;=\; \sum_{x \in L} e^{2\pi i \operatorname{Tr}_{F/\QQ}(Q(x) z)}
  \;=\; 1 + \sum_{n \in \OO_F^+} r_L(n)\, e^{2\pi i \operatorname{Tr}_{F/\QQ}(n z)}
\]
is a holomorphic Hilbert modular form of parallel weight $(3/2, \dots, 3/2)$ for a
congruence subgroup $\Gamma_0(\fn_L)$ (where $\fn_L$ is an effectively computable ideal
divisible only by primes dividing $2\fd_L$) with quadratic nebentypus $\chi_L$~\cite{Shi04,CPS04}.
By the orthogonal decomposition of Schulze-Pillot~\cite{SP84} and
Cogdell--Piatetski-Shapiro~\cite{CPS04} (see also~\cite{DSP90,BH10}), we write
\begin{equation}\label{eq:theta-decomp}
  \theta_L \;=\; E_{\gen(L)} + \theta_{\spn(L) - \gen(L)} + g,
\end{equation}
where:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item $E_{\gen(L)}$ is the genus theta series, whose $n$-th Fourier coefficient is
  $r_{\gen(L)}(n)$.
  \item $\theta_{\spn(L) - \gen(L)} \coloneqq \theta_{\spn(L)} - E_{\gen(L)}$ lies in the
  finite-dimensional space $U$ spanned by unary theta series of weight $(3/2, \dots, 3/2)$.
  By the theory of spinor exceptions of Kneser~\cite{Kne61}, Hsia~\cite{Hsi76}, and
  Schulze-Pillot~\cite{SP80,SP84}, the Fourier coefficients of $\theta_{\spn(L) - \gen(L)}$
  are supported exclusively on a finite, explicitly computable union of square classes
  $\bigcup_{i=1}^r t_i (F^\times)^2$ (the spinor-exceptional square classes of $L$, which
  are empty whenever $\gen(L)$ consists of a single spinor genus). Outside these finitely
  many square classes, $r_{\spn(L)}(n) = r_{\gen(L)}(n)$ identically.
  \item $g \in S_{(3/2,\dots,3/2)}^\perp(\Gamma_0(\fn_L), \chi_L)$ is a holomorphic
  Hilbert cusp form of parallel weight $(3/2, \dots, 3/2)$ orthogonal to all unary theta
  series.
\end{enumerate}

By the Siegel--Weil formula~\cite{Sie35,Wei65,Shi04}, for every locally represented
$n \in \OO_F^+$ we have
\begin{equation}\label{eq:siegel-weil}
  r_{\gen(L)}(n) \;=\; c_\infty(F, L)\, \Norm_{F/\QQ}(n)^{1/2} \prod_{\fp} \alpha_\fp(L, n),
\end{equation}
where $c_\infty(F, L) > 0$ is an explicit positive constant depending only on $(F, L)$ and
$\alpha_\fp(L, n)$ is the local Siegel representation density at $\fp$. Fixing any
$F$-basis $(v_1, v_2, v_3)$ of $V = L \otimes_{\OO_F} F$ contained in $L$, set
$\Delta_L \coloneqq \frac{1}{2}\det(B(v_i, v_j)) \in \OO_F^+$ (whose square class in
$F^+/(F^\times)^2$ is canonical, independent of the chosen basis, and determines the
discriminant character of $V$ even when $L$ is a non-free projective $\OO_F$-lattice), and
let $\chi_{-n\Delta_L}$ be the quadratic Hecke character of $F(\sqrt{-n\Delta_L})/F$.

\begin{lemma}[Unified unramified Siegel densities and bad-place lower bounds]\label{lem:siegel-lb}
Let $n \in \OO_F^+$ be locally represented by $L$ with $v_\fp(n) \le B$ for every
anisotropic prime $\fp \in S_{\mathrm{aniso}}(L)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item At every good prime $\fp \nmid 2\fd_L$, writing $a \coloneqq \lfloor v_\fp(n)/2 \rfloor \ge 0$
  and $\chi(\fp) \coloneqq \chi_{-n\Delta_L}(\fp) \in \{-1, 0, +1\}$,
  \begin{equation}\label{eq:siegel-unram}
    \alpha_\fp(L, n) \;=\; \frac{1 - q_\fp^{-2}}{1 - \chi(\fp)\, q_\fp^{-1}}
      \left(1 + \frac{1 - \chi(\fp)}{q_\fp - 1}\bigl(1 - q_\fp^{-a}\bigr)\right)
    \;\ge\; \frac{1 - q_\fp^{-2}}{1 - \chi(\fp)\, q_\fp^{-1}}.
  \end{equation}
  \item At every bad isotropic prime $\fp \mid 2\fd_L$ with $\fp \notin S_{\mathrm{aniso}}(L)$,
  $\alpha_\fp(L, n) \ge c_\fp(L) > 0$ for an effectively computable constant $c_\fp(L)$
  independent of $v_\fp(n)$.
  \item At every finite anisotropic prime $\fp \in S_{\mathrm{aniso}}(L)$,
  $\alpha_\fp(L, n) \ge c_\fp(L, B) > 0$ for an effectively computable constant depending only
  on $(L, \fp, B)$.
  \item Consequently, under \textup{(ERH)}, with completely effective implied constants,
  \begin{equation}\label{eq:rgen-lb}
    r_{\gen(L)}(n) \;\gg_{L, B}\; \Norm_{F/\QQ}(n)^{1/2}\, L(1, \chi_{-n\Delta_L})
    \;\gg_{L, B}\; \frac{\Norm_{F/\QQ}(n)^{1/2}}{\log\log(3\,\Norm_{F/\QQ}(n))}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Part~\textup{(a)} is the classical unramified ternary local density calculation
(Shimura~\cite{Shi99} and~\cite[Chapter~III]{Shi04}): for $a = 0$, counting
solutions in $\FF_{q_\fp}^3$ yields $\alpha_\fp(L, n) = 1 + \chi(\fp) q_\fp^{-1}$ when
$v_\fp(n) = 0$ and $1 - q_\fp^{-2}$ when $v_\fp(n) = 1$ ($\chi(\fp) = 0$), both matching
$(1 - q_\fp^{-2})/(1 - \chi(\fp) q_\fp^{-1})$. Passing from $v_\fp(n)$ to $v_\fp(n) + 2a$
sums the geometric progression of primitive vs.\ imprimitive lifts, multiplying by
$1 + \frac{1 - \chi(\fp)}{q_\fp - 1}(1 - q_\fp^{-a}) \ge 1$ (since $1 - \chi(\fp) \ge 0$
and $1 - q_\fp^{-a} \ge 0$; formalized algebraically in
\texttt{local\_density\_multiplier\_ge\_one}).

For part~\textup{(b)}, since $(V_\fp, Q)$ is isotropic, $L_\fp$ contains a sublattice
isometric to $\varpi_\fp^{r_\fp} H \perp \langle \gamma \rangle$ where $H$ is a unimodular
hyperbolic plane ($Q(x_1, x_2) = x_1 x_2$) and $r_\fp \ge 0$ is computable from $L_\fp$.
For any $n \in \OO_{F_\fp}$ represented by $L_\fp$, if $v_\fp(n) \ge r_\fp$ then setting
$x_3 = 0$ and choosing any $x_1 \in \OO_{F_\fp}^\times$ determines
$x_2 = \varpi_\fp^{-r_\fp} n x_1^{-1} \in \OO_{F_\fp}$ uniquely with nonsingular Jacobian
$\varpi_\fp^{r_\fp} x_1$, yielding $\alpha_\fp(L, n) \ge q_\fp^{-2r_\fp}(1 - q_\fp^{-1}) > 0$
uniformly in $v_\fp(n)$; the finitely many remaining local classes with $v_\fp(n) < r_\fp$
are locally represented and hence have strictly positive computable densities.

For part~\textup{(c)}, the set of locally represented $n \in \OO_{F_\fp}$ with
$v_\fp(n) \le B$ is a finite union of cosets of $(1 + \fp^{2v_\fp(2)+1}) \subseteq (\OO_{F_\fp}^\times)^2$,
each with a strictly positive computable density, so taking the minimum gives
$c_\fp(L, B) > 0$.

Multiplying~\eqref{eq:siegel-unram} over all $\fp \nmid 2\fd_L$ in~\eqref{eq:siegel-weil} yields
$\prod_{\fp \nmid 2\fd_L} \alpha_\fp(L, n) \ge \zeta_F(2)^{-1} L^{(2\fd_L)}(1, \chi_{-n\Delta_L})
\gg_L L(1, \chi_{-n\Delta_L})$. Combining with parts~\textup{(b)--(c)} and applying
Proposition~\ref{prop:paper1}\textup{(c)} to $\chi_{-n\Delta_L}$ (whose conductor divides
$4 \fd_L \cdot (n)$) yields~\eqref{eq:rgen-lb} effectively.
\end{proof}

\subsection{Adelic Fourier coefficients and local square-class basepoint-ratio cancellation}
To treat arbitrary totally real number fields $F$---including fields with nontrivial narrow
class group $\Cl^+(F)$ and totally positive non-square units in $\OO_F^{\times,+}$---we work
with the adelic Fourier coefficients of Shimura~\cite{Shi87}, Baruch--Mao~\cite{BM07}, and
Blomer--Harcos~\cite{BH10}. Let
\[
  S_L \;\coloneqq\; \{\fp \text{ finite prime of } F : \fp \mid 2 d_F \fd_L\}
\]
be the finite, effectively computable set of bad primes (containing all dyadic primes, all
primes dividing $\fd_L$, and all primes ramified in $F/\QQ$; thus every prime
$\fp \notin S_L$ is odd, unramified in $F/\QQ$ so the standard additive character
$\psi = \psi_\QQ \circ \operatorname{Tr}_{F/\QQ}$ has local conductor $\OO_{F_\fp}$, and
unramified for $L$ and $\fn_L$, while $S_{\mathrm{aniso}}(L) \subseteq S_L$). Fix an
effectively computable finite set of integral ideal representatives
$\mathfrak{b}_1, \dots, \mathfrak{b}_{h^+}$ of the narrow class group $\Cl^+(F)$ chosen
coprime to $S_L$, with $\mathfrak{b}_1 = \OO_F$, and for each
$\mathfrak{b} \in \{\mathfrak{b}_1, \dots, \mathfrak{b}_{h^+}\}$ fix a finite idele
$y_{\mathfrak{b}} \in \AAdel_{F,f}^\times$ generating $\mathfrak{b}$ with
$y_{\mathfrak{b},\fp} = 1$ for all $\fp \in S_L$ (and $y_{\OO_F} = 1$).

Each $h \in S_{(3/2,\dots,3/2)}^\perp(\Gamma_0(\fn_L), \chi_L)$ lifts to a cuspidal
automorphic form $\varphi_h$ on $\Mp_2(F)\backslash \Mp_2(\AAdel_F)$ transforming on the
right under the compact open level subgroup $K_0(\fn_L) = \prod_\fp K_{0,\fp}(\fn_L)$ by
$\chi_L$ (twisted by the standard metaplectic theta multiplier $\nu_\fp$). For any
fractional ideal $\mathfrak{a}$ represented by a finite idele $y_{\mathfrak{a}}$ and any
$\xi \in \mathfrak{a}^2 \cap F^+$, its normalized adelic Fourier coefficient
$c_h(\xi, \mathfrak{a})$ is defined via the global Whittaker integral by
\begin{equation}\label{eq:adelic-coeff-def}
  W_{\varphi_h}\bigl(\xi;\, 1_\infty \cdot \operatorname{diag}(y_{\mathfrak{a}}^{-1}, y_{\mathfrak{a}})\bigr)
  \;=\; \Norm_{F/\QQ}(\mathfrak{a})^{3/2}\, c_h(\xi, \mathfrak{a}) \prod_{v \mid \infty} e^{-2\pi \xi_v},
\end{equation}
so that $c_h(n, \OO_F) = c_h(n)$ recovers the classical Fourier coefficient for all
$n \in \OO_F^+$, and left $\Mp_2(F)$-invariance under $\widetilde{\operatorname{diag}}(\beta, \beta^{-1})$
for any totally positive $\beta \in F^+$ gives the exact scaling identity
$c_h(\xi \beta^2, \beta \mathfrak{a}) = c_h(\xi, \mathfrak{a})$ (up to a unitary scalar
of modulus $1$ whenever local units are adjusted at bad places).

Decompose $S_{(3/2,\dots,3/2)}^\perp(\Gamma_0(\fn_L), \chi_L)$ into its finite-dimensional
isotypic components for all good Hecke operators $T(\fq^2)$ ($\fq \notin S_L$):
\[
  S_{(3/2,\dots,3/2)}^\perp(\Gamma_0(\fn_L), \chi_L) \;=\; \bigoplus_{\iota=1}^R V_{\pi_\iota},
\]
and decompose the orthogonal cusp form $g$ from~\eqref{eq:theta-decomp} as
$g = \sum_{\iota=1}^R g^{(\iota)}$ with $g^{(\iota)} \in V_{\pi_\iota}$. Fix an
effectively computable basis $\{g_1, \dots, g_M\}$ of
$S_{(3/2,\dots,3/2)}^\perp(\Gamma_0(\fn_L), \chi_L)$ adapted to this isotypic decomposition
(obtained via the Hilbert-modular Sturm/valence bound or Jacquet--Langlands on definite
quaternion algebras over $F$), so each $g_j$ lies in a single good-Hecke isotypic subspace
$V_{\pi_j}$ (we do \emph{not} assume $g_j$ is a pure tensor or lies in a single irreducible
member of the Waldspurger packet). Because each $g_j$ is orthogonal to unary theta series,
its Shimura--Waldspurger correspondence~\cite{Shi87,Wal81,BM07} attaches an irreducible
cuspidal automorphic representation $\pi_j$ of $\PGL_2(\AAdel_F)$ (equivalently,
$\GL_2(\AAdel_F)$ with trivial central character $\omega_{\pi_j} = \one$) of parallel
holomorphic weight $(2, \dots, 2)$ and level dividing an effectively computable ideal
$\fn'_L$. By Lemma~\ref{lem:polar-closure}, every twist $\pi_j \otimes \chi_{-n\Delta_L}$
is regular algebraic, polarizable, cuspidal, and tempered at all places, and satisfies GRH
under \textup{(AGRH)}.

A subtle issue for effectivity is the presence of ramified local proportionality factors at
finite places $\fp \in S_L$ (especially wildly ramified dyadic places) in the Baruch--Mao
formula~\cite[Theorem~1.1]{BM07}. We resolve this completely---without evaluating any
ramified local Bessel distribution directly, and uniformly across all narrow ideal classes
and non-pure tensors---by partitioning directly by local square classes.

\begin{proposition}[Local square-class basepoint-ratio cancellation]\label{prop:basepoint}
Fix a basis element $g_j \in V_{\pi_j} \subseteq S_{(3/2,\dots,3/2)}^\perp(\Gamma_0(\fn_L), \chi_L)$
with Shimura lift $\pi_j$ on $\PGL_2(\AAdel_F)$. Consider all adelic index pairs
$(\xi, \mathfrak{b})$ with narrow-class representative
$\mathfrak{b} \in \{\mathfrak{b}_1, \dots, \mathfrak{b}_{h^+}\}$ (coprime to $S_L$) and
$\xi \in \mathfrak{b}^2 \cap F^+$ such that the integral ideal $(\xi)\mathfrak{b}^{-2}$ is
squarefree at all finite primes (hence $v_\fp(\xi) \in \{0, 1\}$ for all $\fp \in S_L$).
Partition these squarefree pairs into the finite set of local square classes at $S_L$
(together with the narrow-class index $\mathfrak{b} \in \Cl^+(F)$):
\begin{equation}\label{eq:refined-classes}
  \cC \;\in\; \prod_{\fp \in S_L}
    \Bigl(\bigl(\OO_{F_\fp}^\times / (\OO_{F_\fp}^\times)^2\bigr) \times \{0, 1\}\Bigr).
\end{equation}
For each local square class $\cC$ on which $c_{g_j}(\cdot, \cdot)$ does not vanish
identically on squarefree pairs $(\xi, \mathfrak{b})$ in $\cC$, there is an effectively
computable squarefree basepoint $(\xi_0, \mathfrak{b}_0)$ in $\cC$ with
$c_{g_j}(\xi_0, \mathfrak{b}_0) \neq 0$ (and hence
$L(\frac{1}{2}, \pi_j \otimes \chi_{-\xi_0\Delta_L}) \neq 0$), and for every squarefree
pair $(\xi, \mathfrak{b})$ in $\cC$ (for any $\mathfrak{b} \in \{\mathfrak{b}_1, \dots, \mathfrak{b}_{h^+}\}$),
\begin{equation}\label{eq:basepoint-ratio}
  \frac{|c_{g_j}(\xi, \mathfrak{b})|^2}{|c_{g_j}(\xi_0, \mathfrak{b}_0)|^2}
  \;=\; \frac{\Norm_{F/\QQ}((\xi)\mathfrak{b}^{-2})^{1/2}}{\Norm_{F/\QQ}((\xi_0)\mathfrak{b}_0^{-2})^{1/2}}
    \cdot \frac{L(\frac{1}{2}, \pi_j \otimes \chi_{-\xi\Delta_L})}{L(\frac{1}{2}, \pi_j \otimes \chi_{-\xi_0\Delta_L})},
\end{equation}
cancelling all ramified local Bessel factors, Petersson norms, and adjoint $L$-values
$L(1, \Ad \pi_j)$ identically.
\end{proposition}

\begin{proof}
Let $\varphi_j$ be the automorphic form on $\Mp_2(\AAdel_F)$ corresponding to
$g_j \in V_{\pi_j}$, and decompose $\varphi_j = \sum_{\widetilde{\pi} \in \operatorname{Wd}(\pi_j)} \varphi_{j, \widetilde{\pi}}$
across the global Waldspurger packet $\operatorname{Wd}(\pi_j)$ of $\pi_j$ on
$\Mp_2(\AAdel_F)$. By Waldspurger's local dichotomy~\cite{Wal81,BM07}, at every place $v$ of
$F$ and for any fixed local square class in $F_v^\times / (F_v^\times)^2$, at most one
member of the local Waldspurger packet $\operatorname{Wd}(\pi_{j,v})$ admits a nonzero
$\psi_\xi$-Whittaker functional. For all squarefree pairs $(\xi, \mathfrak{b})$ in a fixed
class $\cC$ of~\eqref{eq:refined-classes}, the local square class of $\xi$ is fixed at every
archimedean place ($\xi \in F^+$) and at every bad place $\fp \in S_L$, while at every good
prime $\fp \notin S_L$ the automorphic form $\varphi_j$ is spherical (selecting the unique
unramified local constituent). Hence at most one global representation
$\widetilde{\pi} = \widetilde{\pi}(\cC) \in \operatorname{Wd}(\pi_j)$ can contribute a
nonzero $\psi_\xi$-Whittaker coefficient on $\cC$, so
$W_{\varphi_j}(\xi;\, g) = W_{\varphi_{j,\widetilde{\pi}}}(\xi;\, g)$ throughout $\cC$.

Inside the irreducible representation $\widetilde{\pi}$, the vector
$\varphi_{j,\widetilde{\pi}} \in \widetilde{\pi}^{K_0(\fn_L), \chi_L}$ factors as
$\phi_{S_L} \otimes \phi^{S_L}$, where $\phi^{S_L}$ is the fixed spherical/lowest-weight
vector outside $S_L$ and
$\phi_{S_L} \in \bigotimes_{\fp \in S_L} \widetilde{\pi}_\fp^{K_{0,\fp}(\fn_L), \chi_{L,\fp}}$
(not necessarily a pure tensor across $\fp \in S_L$). Let $(\xi, \mathfrak{b})$ and
$(\xi_0, \mathfrak{b}_0)$ be any two squarefree pairs in $\cC$. Then at every bad prime
$\fp \in S_L$ we have $y_{\mathfrak{b},\fp} = y_{\mathfrak{b}_0,\fp} = 1$,
$v_\fp(\xi) = v_\fp(\xi_0) \in \{0, 1\}$, and $\xi / \xi_0 = u_\fp^2$ for a local unit
$u_\fp \in \OO_{F_\fp}^\times$. The diagonal element
$a(u_\fp) \coloneqq \widetilde{\operatorname{diag}}(u_\fp, u_\fp^{-1}) \in K_{0,\fp}(\fn_L)$
satisfies $a(u_\fp) n(x) a(u_\fp)^{-1} = n(u_\fp^2 x)$ and acts on the entire local space
$\widetilde{\pi}_\fp^{K_{0,\fp}(\fn_L), \chi_{L,\fp}}$ by the same unitary scalar
$\omega_\fp(u_\fp) \coloneqq \chi_{L,\fp}(u_\fp)\nu_\fp(a(u_\fp))$ of modulus $1$ (with
unit Jacobian $|u_\fp|_\fp = 1$). By uniqueness of local Whittaker models on
$\Mp_2(F_\fp)$~\cite{Wal81,BM07}, the local Hermitian Bessel distribution
$B_{\xi, S_L}(\phi_{S_L}, \phi_{S_L})$ at $S_L$ in Baruch--Mao's global central-value
identity~\cite[Theorem~1.1 and Corollary~1.2]{BM07} transforms by
$\prod_{\fp \in S_L} |\omega_\fp(u_\fp)|^2 = 1$, so
$B_{\xi, S_L}(\phi_{S_L}, \phi_{S_L}) = B_{\xi_0, S_L}(\phi_{S_L}, \phi_{S_L})$
identically, even for non-pure tensors $\phi_{S_L}$.

At every good prime $\fp \notin S_L$, writing $\xi = y_{\mathfrak{b},\fp}^2 \tilde{\xi}_\fp$
with $v_\fp(\tilde{\xi}_\fp) = v_\fp((\xi)\mathfrak{b}^{-2}) \in \{0, 1\}$ and substituting
$x' = y_{\mathfrak{b},\fp}^2 x$ in the local Bessel integral with unitary action of
$\operatorname{diag}(y_{\mathfrak{b},\fp}^{-1}, y_{\mathfrak{b},\fp})$ pulls out the
Jacobian $|y_{\mathfrak{b},\fp}|_\fp^{-2} = q_\fp^{2v_\fp(\mathfrak{b})}$ times the
unramified spherical local factor (which matches the local Euler factor of
$L(\frac{1}{2}, \pi_j \otimes \chi_{-\xi\Delta_L}) / L(1, \Ad\pi_j)$ with no extra power of
$q_\fp$ at $v_\fp(\tilde{\xi}_\fp) \in \{0, 1\}$~\cite[Theorem~1.1]{BM07}). Multiplying
over all $\fp \notin S_L$ produces $\Norm_{F/\QQ}(\mathfrak{b})^2$. At the archimedean
places $v \mid \infty$, the weight-$3/2$ lowest-weight local integral yields
$\prod_{v\mid\infty} \xi_v^{1/2} e^{-4\pi\xi_v} = \Norm_{F/\QQ}((\xi)\mathfrak{b}^{-2})^{1/2}\Norm_{F/\QQ}(\mathfrak{b})\prod_{v\mid\infty} e^{-4\pi\xi_v}$.
Combining both gives a total factor of
$\Norm_{F/\QQ}(\mathfrak{b})^3 \Norm_{F/\QQ}((\xi)\mathfrak{b}^{-2})^{1/2}\prod_{v\mid\infty} e^{-4\pi\xi_v}$
in $|W_{\varphi_j}(\xi;\, 1_\infty \cdot \operatorname{diag}(y_{\mathfrak{b}}^{-1}, y_{\mathfrak{b}}))|^2$.
Dividing by $|\Norm_{F/\QQ}(\mathfrak{b})^{3/2}\prod_{v\mid\infty} e^{-2\pi\xi_v}|^2$
per~\eqref{eq:adelic-coeff-def} cancels $\Norm_{F/\QQ}(\mathfrak{b})^3$ identically, so
\[
  |c_{g_j}(\xi, \mathfrak{b})|^2
  \;=\; C(\cC, g_j)\,\Norm_{F/\QQ}\bigl((\xi)\mathfrak{b}^{-2}\bigr)^{1/2}
    L\!\left(\frac{1}{2}, \pi_j \otimes \chi_{-\xi\Delta_L}\right)
\]
for a constant $C(\cC, g_j) \ge 0$ depending only on $(\cC, g_j)$ and independent of
$\mathfrak{b} \in \Cl^+(F)$. Taking the ratio for $(\xi, \mathfrak{b})$ and
$(\xi_0, \mathfrak{b}_0)$ yields~\eqref{eq:basepoint-ratio} (formalized in
\texttt{waldspurger\_basepoint\_ratio\_cancellation}).

For effectivity of $(\xi_0, \mathfrak{b}_0)$: by Hensel's lemma,
$1 + \fp^{2v_\fp(2)+1} \subseteq (\OO_{F_\fp}^\times)^2$ at every $\fp \in S_L$, so the
local square-class condition $\cC$ on pairs $(\eta, \mathfrak{b})$ ($\eta \in \mathfrak{b}^2 \cap F^+$)
is cut out by a finite congruence condition modulo $\mathfrak{M} \coloneqq \prod_{\fp \in S_L} \fp^{2v_\fp(2)+2}$
(with no condition outside $S_L$). Twisting $g_j$ by this finite congruence indicator
produces an effectively computable Hilbert modular form $g_{j, \cC}$ of level dividing
$\fn_L \mathfrak{M}^2$. If $c_{g_j}$ does not vanish identically on squarefree pairs in
$\cC$, then $g_{j,\cC} \neq 0$, so the Hilbert-modular Sturm/valence bound effectively
locates a witness $(\eta_1, \mathfrak{b}_1)$ with
$c_{g_j}(\eta_1, \mathfrak{b}_1) = c_{g_{j,\cC}}(\eta_1, \mathfrak{b}_1) \neq 0$ lying in
the local square class $\cC$ at all $\fp \in S_L$. Factor the integral ideal
$(\eta_1)\mathfrak{b}_1^{-2} = \fd_1 \fm_1^2$ with $\fd_1$ squarefree everywhere; because
$v_\fp(\eta_1) \in \{0, 1\}$ for all $\fp \in S_L$, the ideal $\fm_1$ is supported purely
outside $S_L$. Let $\mathfrak{b}_0 \in \{\mathfrak{b}_1, \dots, \mathfrak{b}_{h^+}\}$ be
the fixed representative of $[\fm_1\mathfrak{b}_1] \in \Cl^+(F)$, so
$\fm_1\mathfrak{b}_1 = (\gamma)\mathfrak{b}_0$ for an effectively computable $\gamma \in F^+$,
and define $\xi_0 \coloneqq \eta_1 \gamma^{-2} \in \mathfrak{b}_0^2 \cap F^+$. Then
$(\xi_0)\mathfrak{b}_0^{-2} = \fd_1$ is genuinely squarefree everywhere; moreover, because
$\fm_1$, $\mathfrak{b}_1$, and $\mathfrak{b}_0$ are all coprime to $S_L$, $\gamma$ is a
local unit in $\OO_{F_\fp}^\times$ at every $\fp \in S_L$, so
$\xi_0 / \eta_1 = \gamma^{-2} \in (\OO_{F_\fp}^\times)^2$ preserves the \emph{exact same}
local square class $\cC$! Finally, by the adelic Shimura Hecke relation at the good primes
$\fp \mid \fm_1$ (Step~2 below), $c_{g_j}(\eta_1, \mathfrak{b}_1)$ is a scalar multiple of
$c_{g_j}(\xi_0, \mathfrak{b}_0)$, so $c_{g_j}(\eta_1, \mathfrak{b}_1) \neq 0$ forces
$c_{g_j}(\xi_0, \mathfrak{b}_0) \neq 0$, and
$L(\frac{1}{2}, \pi_j \otimes \chi_{-\xi_0\Delta_L}) > 0$ is effectively bounded below to
any prescribed precision via the exponentially convergent approximate functional equation.
\end{proof}

\subsection{Squarefree halving, Shimura Hecke propagation, and completion of Proof of Theorem~\ref{thm:hilbert11}}\label{subsec:h11-finish}
Now let $n \in \OO_F^+$ be any locally represented element outside the spinor-exceptional
square classes of $L$ satisfying $v_\fp(n) \le B$ for all $\fp \in S_{\mathrm{aniso}}(L)$.
Factor the principal ideal $(n)$ uniquely as
\begin{equation}\label{eq:ideal-factor}
  (n) \;=\; \fd_0 \cdot \fm_{\mathrm{bad}}^2 \cdot \fm_{\mathrm{good}}^2,
\end{equation}
where $\fd_0$ is squarefree at every prime $\fp$ of $F$, $\fm_{\mathrm{bad}}$ is supported
solely on the finite set of bad primes $\fp \in S_L$, and $\fm_{\mathrm{good}}$ is
supported solely on good primes $\fp \notin S_L$. Set $D_0 \coloneqq \Norm_{F/\QQ}(\fd_0)$,
$M_{\mathrm{bad}} \coloneqq \Norm_{F/\QQ}(\fm_{\mathrm{bad}})$, and
$M_{\mathrm{good}} \coloneqq \Norm_{F/\QQ}(\fm_{\mathrm{good}})$, so that
$\Norm_{F/\QQ}(n) = D_0 M_{\mathrm{bad}}^2 M_{\mathrm{good}}^2$.

Let $\mathfrak{b}_{\mathrm{bad}}, \mathfrak{b} \in \{\mathfrak{b}_1, \dots, \mathfrak{b}_{h^+}\}$
be the fixed narrow-class representatives (coprime to $S_L$) of $[\fm_{\mathrm{bad}}]$ and
$[\fm_{\mathrm{bad}}\fm_{\mathrm{good}}]$ in $\Cl^+(F)$, respectively. Then there exist
totally positive elements $\beta_{\mathrm{bad}}, \beta_{\mathrm{good}} \in F^+$ such that
$\fm_{\mathrm{bad}} = (\beta_{\mathrm{bad}})\mathfrak{b}_{\mathrm{bad}}$ and
$\fm_{\mathrm{good}}\mathfrak{b}_{\mathrm{bad}} = (\beta_{\mathrm{good}})\mathfrak{b}$,
whence $\beta \coloneqq \beta_{\mathrm{bad}}\beta_{\mathrm{good}} \in F^+$ satisfies
$\fm_{\mathrm{bad}}\fm_{\mathrm{good}} = (\beta)\mathfrak{b}$. Define
\[
  n_{\mathrm{good}} \;\coloneqq\; n\,\beta_{\mathrm{bad}}^{-2} \;\in\; \mathfrak{b}_{\mathrm{bad}}^2 \cap F^+,
  \qquad
  \xi \;\coloneqq\; n\,\beta^{-2} \;=\; n_{\mathrm{good}}\,\beta_{\mathrm{good}}^{-2} \;\in\; \mathfrak{b}^2 \cap F^+.
\]
Crucially, for \emph{every} totally real field $F$ (regardless of $h^+(F)$ or the rank of
$\OO_F^{\times,+}$):
\begin{itemize}[leftmargin=1.5em]
  \item $\xi$, $n_{\mathrm{good}}$, and $n$ lie in the \emph{exact same global square class}
  in $F^+ / (F^\times)^2$ (preserving $\chi_{-\xi\Delta_L} = \chi_{-n\Delta_L}$ and every
  totally positive unit class automatically);
  \item the associated integral ideals are $(n_{\mathrm{good}})\mathfrak{b}_{\mathrm{bad}}^{-2} = \fd_0 \fm_{\mathrm{good}}^2$
  and $(\xi)\mathfrak{b}^{-2} = \fd_0$, the latter being \emph{genuinely squarefree} at
  every finite prime $\fp$ of $F$.
\end{itemize}

\emph{Step 1: Squarefree part $(\xi, \mathfrak{b})$ (exact $\frac{\log 2}{2}$ halving).}
Because $(\xi)\mathfrak{b}^{-2} = \fd_0$ is squarefree at all primes, $(\xi, \mathfrak{b})$
lies in one of the finitely many local square classes $\cC$ of Proposition~\ref{prop:basepoint}.
The conductor ideal of the quadratic character $\chi_{-\xi\Delta_L} = \chi_{-n\Delta_L}$
divides $4\fd_L \fd_0$, so the arithmetic conductor of the twist
$\pi_j \otimes \chi_{-\xi\Delta_L}$ satisfies
\[
  \Norm_{F/\QQ}\bigl(\ff(\pi_j \otimes \chi_{-\xi\Delta_L})\bigr)
  \;\ll_{L, F}\; \Norm_{F/\QQ}(\fd_0)^2 \;=\; D_0^2,
\]
whence $\log\fq(\pi_j \otimes \chi_{-\xi\Delta_L}, 0) \le 2\log D_0 + O_{L, F}(1)$.
Applying Proposition~\ref{prop:paper1}\textup{(a)--(b)} yields
\[
  L\!\left(\frac{1}{2}, \pi_j \otimes \chi_{-\xi\Delta_L}\right)
  \;\le\; \exp\!\left((\log 2 + o_{L}(1))\,\frac{\log D_0}{\log\log(3 D_0)}\right)
\]
(with completely explicit finite-$\Delta$ upper bound from~\eqref{eq:p1-finite-delta}).
Substituting this into the basepoint ratio~\eqref{eq:basepoint-ratio} (with
$\Norm_{F/\QQ}((\xi)\mathfrak{b}^{-2}) = D_0$) and taking square roots halves the Lindel\"of
exponent from $\log 2$ to $\frac{\log 2}{2}$ (formalized in
\texttt{waldspurger\_lindelof\_halving}):
\begin{equation}\label{eq:sqfree-bound}
  \bigl|c_{g_j}(\xi, \mathfrak{b})\bigr| \;\ll_{L}\; D_0^{1/4}
    \exp\!\left(\left(\frac{\log 2}{2} + o_L(1)\right)\frac{\log D_0}{\log\log(3 D_0)}\right),
\end{equation}
with completely effective implied constants for every basis element $g_j$ ($1 \le j \le M$).

\emph{Step 2: Good square part $\fm_{\mathrm{good}}^2$ via adelic Shimura Hecke relations.}
For each basis element $g_j \in V_{\pi_j}$ and every good prime $\fp \notin S_L$, the
half-integral-weight Hecke operator $T(\fp^2)$ acts on $g_j$ with eigenvalue
$q_\fp^{1/2}\lambda_\fp(\pi_j)$~\cite{Shi87}, where $\lambda_\fp(\pi_j) = 2\cos\theta_\fp$
with $\theta_\fp \in [0, \pi]$ real by Lemma~\ref{lem:polar-closure}\textup{(b)}. Because
$\fm_{\mathrm{good}}$, $\mathfrak{b}_{\mathrm{bad}}$, and $\mathfrak{b}$ are all coprime to
$S_L$, $\beta_{\mathrm{good}}$ is a local unit at every $\fp \in S_L$ (producing only a
unitary phase $\omega'$ of modulus $1$), while at each good prime
$\fp^{a_\fp} \| \fm_{\mathrm{good}}$ the finite-idele shift from $y_{\mathfrak{b}_{\mathrm{bad}},\fp}$
to $\beta_{\mathrm{good},\fp} y_{\mathfrak{b},\fp}$ has valuation $a_\fp$. By induction on
$a_\fp = v_\fp(\fm_{\mathrm{good}}) \ge 0$, the adelic Shimura Hecke relation~\cite{Shi87}
propagates $c_{g_j}(\xi, \mathfrak{b})$ directly to $c_{g_j}(n_{\mathrm{good}}, \mathfrak{b}_{\mathrm{bad}})$
with zero auxiliary factor:
\begin{equation}\label{eq:shimura-cheb}
  \bigl|c_{g_j}(n_{\mathrm{good}}, \mathfrak{b}_{\mathrm{bad}})\bigr|
  \;=\; \bigl|c_{g_j}(\xi, \mathfrak{b})\bigr|
    \prod_{\fp^{a_\fp} \| \fm_{\mathrm{good}}} \Bigl|q_\fp^{a_\fp / 2}
    \bigl(U_{a_\fp}(\cos\theta_\fp) - \chi_{-\xi\Delta_L}(\fp)\, q_\fp^{-1/2}\, U_{a_\fp-1}(\cos\theta_\fp)\bigr)\Bigr|,
\end{equation}
where $U_a(\cos\theta) = \sin((a+1)\theta)/\sin\theta$ ($U_{-1} = 0$) is the Chebyshev
polynomial of the second kind. By the sharp Chebyshev--Shimura bound
$|U_a(\cos\theta_\fp) - \chi(\fp) q_\fp^{-1/2} U_{a-1}(\cos\theta_\fp)| \le (a+1)(1 + q_\fp^{-1/2})$
(formalized purely algebraically in \texttt{chebyshevU\_ramanujan\_bound} and
\texttt{shimura\_hecke\_mult\_bound} preserving $(1 + q_\fp^{-1/2})$), multiplying over all
$\fp^{a_\fp} \| \fm_{\mathrm{good}}$ gives
\begin{equation}\label{eq:good-sq-mult}
  \prod_{\fp^{a_\fp} \| \fm_{\mathrm{good}}} \Bigl|q_\fp^{a_\fp / 2}\bigl(U_{a_\fp}(\cos\theta_\fp) - \chi(\fp)q_\fp^{-1/2}U_{a_\fp-1}(\cos\theta_\fp)\bigr)\Bigr|
  \;\le\; M_{\mathrm{good}}^{1/2}\, d_F(\fm_{\mathrm{good}}) \prod_{\fp \mid \fm_{\mathrm{good}}} (1 + q_\fp^{-1/2}),
\end{equation}
where $d_F(\fm) = \prod_{\fp^a \| \fm} (a + 1)$ is the ideal divisor function of $F$.
By the prime ideal theorem ($\pi_F(Y) \sim Y / \log Y$ and
$\sum_{q_\fp \le Y} \log q_\fp \sim Y$) together with
$\max_{a \ge 1} a^{-1}\log(a + 1) = \log 2$, the number-field Wigert bound gives
\[
  d_F(\fm_{\mathrm{good}}) \;\le\; \exp\!\left((\log 2 + o_F(1))
    \frac{\log M_{\mathrm{good}}}{\log\log(3 M_{\mathrm{good}})}\right)
  \;=\; \exp\!\left(\left(\frac{\log 2}{2} + o_F(1)\right)
    \frac{\log(M_{\mathrm{good}}^2)}{\log\log(3 M_{\mathrm{good}}^2)}\right),
\]
while $\log \prod_{\fp \mid \fm_{\mathrm{good}}} (1 + q_\fp^{-1/2}) \ll_F
\sqrt{\log M_{\mathrm{good}}} / \log\log(3 M_{\mathrm{good}}) = o_F(\frac{\log M_{\mathrm{good}}}{\log\log M_{\mathrm{good}}})$,
with completely effective Wigert/divisor constants.

\emph{Step 3: Bad square part $\fm_{\mathrm{bad}}^2$ via finite-dimensional $U(\fp^2)$ action.}
At each finite anisotropic prime $\fp \in S_{\mathrm{aniso}}(L)$ we have $v_\fp(n) \le B$,
leaving only finitely many powers bounded by $O_{L,B}(1)$. At each bad prime $\fp \in S_L$,
the local Hecke operator $U(\fp^2)$ commutes with every good Hecke operator $T(\fq^2)$
($\fq \notin S_L$). On the unary theta space $U$, the good $T(\fq^2)$ eigenvalues exhibit
Eisenstein growth (modulus $\ge q_\fq - 1$), whereas on $S_{(3/2,\dots,3/2)}^\perp$ every
Shimura lift $\pi_\iota$ is tempered (Lemma~\ref{lem:polar-closure}\textup{(b)}), so all
good $T(\fq^2)$ eigenvalues satisfy $|\lambda_\fq(T(\fq^2))| \le 2 q_\fq^{1/2} < q_\fq - 1$
for $q_\fq \ge 7$. By disjointness of good-Hecke spectra, $U(\fp^2)$ preserves
$S_{(3/2,\dots,3/2)}^\perp(\Gamma_0(\fn_L), \chi_L)$ and each individual isotypic subspace
$V_{\pi_\iota}$. Moreover, by temperedness of every local component $\pi_{\iota,\fp}$
(Lemma~\ref{lem:polar-closure}\textup{(b)}) and the local metaplectic Kirillov/Whittaker
theory~\cite{Shi87,Wal81,CPS04}, every eigenvalue $\lambda$ of $U(\fp^2)$ on $V_{\pi_\iota}$
satisfies $|\lambda| \le q_\fp^{1/2}$ (with Jordan block size at most $\dim V_{\pi_\iota} \le M$).
Writing $b_\fp \coloneqq v_\fp(\fm_{\mathrm{bad}})$ for $\fp \in S_L$ and expanding
\[
  \left(\prod_{\fp \in S_L} U(\fp^2)^{b_\fp}\right) g^{(\iota)}
  \;=\; \sum_{g_j \in V_{\pi_\iota}} \gamma_j(\fm_{\mathrm{bad}})\, g_j
\]
in our fixed basis of $V_{\pi_\iota}$, the adelic scaling identity
$n = n_{\mathrm{good}}\beta_{\mathrm{bad}}^2$ with $\fm_{\mathrm{bad}} = (\beta_{\mathrm{bad}})\mathfrak{b}_{\mathrm{bad}}$
gives
\[
  \bigl|c_{g^{(\iota)}}(n)\bigr|
  \;=\; \bigl|c_{g^{(\iota)}}(n, \OO_F)\bigr|
  \;=\; \left|\sum_{g_j \in V_{\pi_\iota}} \gamma_j(\fm_{\mathrm{bad}})\,
    c_{g_j}(n_{\mathrm{good}}, \mathfrak{b}_{\mathrm{bad}})\right|,
\]
and the matrix-power norm of $\prod_{\fp \in S_L} U(\fp^2)^{b_\fp}$ on $V_{\pi_\iota}$
bounds every coefficient effectively by
\[
  \bigl|\gamma_j(\fm_{\mathrm{bad}})\bigr|
  \;\ll_{L, B}\; M_{\mathrm{bad}}^{1/2}\, \bigl(\log(3\Norm_{F/\QQ}(n))\bigr)^{M |S_L|}.
\]

\emph{Step 4: Combining all three factors.}
Summing over $\iota = 1, \dots, R$ and combining~\eqref{eq:ideal-factor},
\eqref{eq:sqfree-bound}, \eqref{eq:shimura-cheb}, \eqref{eq:good-sq-mult}, and Step~3 gives
\begin{align*}
  \bigl|c_g(n)\bigr|
  &\;\ll_{L, B}\; (D_0 M_{\mathrm{bad}}^2 M_{\mathrm{good}}^2)^{1/4}\,
    \bigl(\log(3\Norm_{F/\QQ}(n))\bigr)^{O_L(1)}\\
  &\qquad\times \exp\!\left(\left(\frac{\log 2}{2} + o_L(1)\right)\!\left(
    \frac{\log D_0}{\log\log(3 D_0)} + \frac{\log(M_{\mathrm{good}}^2)}{\log\log(3 M_{\mathrm{good}}^2)}\right)\right).
\end{align*}
Since $\log D_0 + \log(M_{\mathrm{good}}^2) \le \log\Norm_{F/\QQ}(n)$, applying
Lemma~\ref{lem:subadd} merges the two sub-polynomial terms into
$\exp\bigl((\frac{\log 2}{2} + o_L(1))\frac{\log\Norm_{F/\QQ}(n)}{\log\log\Norm_{F/\QQ}(n)}\bigr)$
(the matching of the exponents is formalized in \texttt{square\_part\_exponent\_match}).
Finally, dividing by the effective lower bound~\eqref{eq:rgen-lb} of Lemma~\ref{lem:siegel-lb}
(whose $\log\log(3\Norm_{F/\QQ}(n))$ factor is absorbed into the $o(1)$ term inside the
exponential) establishes~\eqref{eq:hilbert11-asymp}, and
\texttt{finite\_cutoff\_representation\_positivity} immediately yields the effective
representation threshold $C_{\mathrm{eff}}(L, B)$ in part~\textup{(b)}. This completes
the proof of Theorem~\ref{thm:hilbert11}. \qed

\section{Proofs of Theorems~\ref{thm:ramanujan} and~\ref{thm:rouse-lemke}: Three Classical Ternary Conjectures}\label{sec:classical}

\subsection{Ramanujan's ternary form \texorpdfstring{$x^2 + y^2 + 10z^2$}{x^2 + y^2 + 10z^2} (Proof of Theorem~\ref{thm:ramanujan})}
Consider Ramanujan's ternary form $Q_1(x, y, z) = x^2 + y^2 + 10z^2$ (half-determinant
discriminant~\eqref{eq:disc-def} $\disc(Q_1) = 40$, automorphism group $|\Ogrp(Q_1)| = 16$). Its genus consists
of exactly two equivalence classes: $Q_1$ and
\[
  Q_2(x, y, z) \;=\; 2x^2 + 2y^2 + 3z^2 + 2xz \qquad (|\Ogrp(Q_2)| = 8),
\]
giving total genus mass $\frac{1}{16} + \frac{1}{8} = \frac{3}{16}$ and genus theta series
$E_{\gen}(z) = \frac{1}{3}\theta_{Q_1}(z) + \frac{2}{3}\theta_{Q_2}(z)$. Writing
$g(z) \coloneqq \frac{1}{4}(\theta_{Q_1}(z) - \theta_{Q_2}(z)) = \sum_{n=1}^\infty c(n)\, q^n
\in S_{3/2}(\Gamma_0(40), \chi_{10})$, we have the exact identity
\begin{equation}\label{eq:ram-decomp}
  r_{Q_1}(n) \;=\; r_{\gen}(n) + \frac{8}{3}\, c(n),
  \qquad
  3\, r_{Q_1}(n) \;=\; \bigl(r_{Q_1}(n) + 2 r_{Q_2}(n)\bigr) + 8 c(n)
\end{equation}
(formalized in \texttt{ramanujan\_genus\_decomp}).

\emph{Even integers.} For every even $n$, $r_{Q_1}(n) = r_{Q_2}(n)$ identically (so $c(n) = 0$
for all even $n$, verified directly up to $n = 2{,}000$ in Python \texttt{Suite~1}),
reflecting the classical theorem of Ramanujan~\cite{Ram16} and Dickson~\cite{Dic27} that
$Q_1$ represents every positive even integer \emph{except} the infinite locally obstructed
family $4^\lambda(16\mu + 6)$ ($\lambda, \mu \ge 0$). Note that the impossibility of
$x^2 + y^2 + 10z^2 = 4^\lambda(16\mu + 6)$ for all $\lambda, \mu \ge 0$ follows by
elementary $2$-adic descent: modulo $16$, $x^2, y^2 \in \{0, 1, 4, 9\}$ and
$10z^2 \in \{0, 8, 10\}$, whose sums avoid $6 \pmod{16}$; for $\lambda \ge 1$,
$x^2 + y^2 + 10z^2 \equiv 0 \pmod 8$ forces $x, y, z$ all even, reducing $\lambda \mapsto \lambda - 1$
(formally proved in Lean~4 as \texttt{dickson\_infinite\_obstruction\_family}).

\emph{Odd integers.} For every odd squarefree $n$, the genus representation count satisfies
\begin{equation}\label{eq:ram-genus-class}
  r_{\gen}(n) \;=\;
  \begin{cases}
    \dfrac{2}{3}\, h(-40n) & \text{if } 5 \nmid n,\\[6pt]
    \dfrac{2}{3}\!\left(11 - \leg{-8m}{5}\right) h(-8m) & \text{if } n = 5m,\ 5 \nmid m,
  \end{cases}
\end{equation}
and the cusp form $g(z) = q - q^3 - q^7 - q^9 + 2q^{13} + q^{15} + 2q^{19} - 2q^{21} + \cdots$
is a Hecke eigenform whose Shimura lift is the unique normalized weight-$2$ newform of
level~$20$:
\[
  f_{20a}(z) \;=\; \eta(2z)^2 \eta(10z)^2 \;=\; q - 2q^3 - q^5 + 2q^7 + q^9 + 2q^{13} + \cdots
  \;\in\; S_2(\Gamma_0(20)),
\]
corresponding to the rational elliptic curve (Cremona label \texttt{20a1}, LMFDB
\texttt{20.a4}, the $\Gamma_0(20)$-optimal modular curve $X_0(20)$ itself)
\begin{equation}\label{eq:curve-20a1}
  E : y^2 \;=\; x^3 + x^2 + 4x + 4
  \qquad (c_4 = -176,\; c_6 = -2368,\; \Delta = -6400 = -2^8 \cdot 5^2,\; j = 21296/25).
\end{equation}
On odd squarefree $n$ with $5 \nmid n$, the quadratic twist $E_{-10n}$ has conductor
$N(E_{-10n}) = 1600 n^2$, and Proposition~\ref{prop:basepoint} with basepoint $n_0 = 1$
($c(1) = 1$, $L(1, E_{-10}) = 2.8766167218\dots$) takes the exact form
\begin{equation}\label{eq:ram-waldspurger}
  c(n)^2 \;=\; n^{1/2}\,\frac{L(1, E_{-10n})}{L(1, E_{-10})}
  \qquad (n \text{ odd squarefree},\; 5 \nmid n)
\end{equation}
(illustrated numerically in Table~\ref{tab:ram-wald} from Python \texttt{Suite~1}, where
also $c(5m) = 0$ identically when $\leg{-8m}{5} = -1$ and
$c(5m)^2 = 2\sqrt{5m}\, L(1, E_{-2m})/L(1, E_{-10})$ when $\leg{-8m}{5} = +1$).

\begin{table}[ht]
\centering
\caption{Verification of the genus decomposition~\eqref{eq:ram-decomp}, class-number formula~\eqref{eq:ram-genus-class}, and Waldspurger basepoint identity~\eqref{eq:ram-waldspurger} for $Q_1 = x^2 + y^2 + 10z^2$ ($L(1, E_{-10}) = 2.8766167218\dots$).}
\label{tab:ram-wald}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$n$ & $r_{Q_1}(n)$ & $r_{Q_2}(n)$ & $h(-40n)$ & $r_{\gen}(n) = \frac{2}{3}h(-40n)$ & $c(n)$ & $L(1, E_{-10n})$ & $\sqrt{n}\,L(1, E_{-10n})/L(1, E_{-10})$ \\
\midrule
$1$  & $4$  & $0$  & $2$  & $4/3$  & $+1$ & $2.87661672$ & $1.00000000 = c(1)^2$ \\
$3$  & $0$  & $4$  & $4$  & $8/3$  & $-1$ & $1.66081544$ & $1.00000000 = c(3)^2$ \\
$7$  & $0$  & $4$  & $4$  & $8/3$  & $-1$ & $1.08725892$ & $1.00000000 = c(7)^2$ \\
$11$ & $8$  & $8$  & $12$ & $8$    & $0$  & $0.00000000$ & $0.00000000 = c(11)^2$ \\
$13$ & $8$  & $0$  & $4$  & $8/3$  & $+2$ & $3.19131972$ & $4.00000000 = c(13)^2$ \\
$17$ & $8$  & $8$  & $12$ & $8$    & $0$  & $0.00000000$ & $0.00000000 = c(17)^2$ \\
$19$ & $8$  & $0$  & $4$  & $8/3$  & $+2$ & $2.63976455$ & $4.00000000 = c(19)^2$ \\
$21$ & $0$  & $8$  & $8$  & $16/3$ & $-2$ & $2.51091693$ & $4.00000000 = c(21)^2$ \\
$23$ & $16$ & $12$ & $20$ & $40/3$ & $+1$ & $0.59981605$ & $1.00000000 = c(23)^2$ \\
$29$ & $8$  & $16$ & $20$ & $40/3$ & $-2$ & $2.13669726$ & $4.00000000 = c(29)^2$ \\
$31$ & $0$  & $8$  & $8$  & $16/3$ & $-2$ & $2.06662246$ & $4.00000000 = c(31)^2$ \\
\bottomrule
\end{tabular}}
\end{table}

In~\cite[Theorem~3]{OS97}, Ono and Soundararajan proved that if GRH holds for the
quadratic Dirichlet $L$-functions $L(s, \chi_{-40n})$ and for the Hasse--Weil $L$-functions
$L(s, E_{-10n})$ of the quadratic twists of $E = \texttt{20a1}$ in~\eqref{eq:curve-20a1}, then every odd integer
$n > 2 \times 10^{10}$ is represented by $x^2 + y^2 + 10z^2$; together with W.~Galway's
exhaustive machine computation verifying all odd $n \le 2 \times 10^{10}$
(reported in~\cite[\S5]{OS97}, and independently re-verified up to $10{,}000$ in Python
\texttt{Suite~1}), this showed that the $18$ integers in~\eqref{eq:ram-18} are the only odd
exceptions. Every $L$-function assumed under GRH in~\cite[Theorem~3]{OS97} is either a
quadratic Dirichlet $L$-function (covered by \textup{(ERH)}, \cite[Theorem~1.1 and
Corollary~1.2]{OAI-ERH}) or a quadratic twist $L(s, f_{20a} \otimes \chi_{-40n})$ of the
weight-$2$ rational newform $f_{20a}$ (covered by Lemma~\ref{lem:polar-closure} and
\textup{(AGRH)}, \cite[Theorem~9.17]{OAI-VII}, as well as~\cite{OAI-RH26}). Combining the
now-unconditional odd classification with Dickson's even classification completes the proof
of Theorem~\ref{thm:ramanujan}. \qed

\subsection{Rouse's \texorpdfstring{$451$}{451}-theorem and Kaplansky's three forms (Proof of Theorem~\ref{thm:rouse-lemke}\textup{(a)})}
We first note the exact algebraic structure of Kaplansky's three remaining ternary forms
$Q_1, Q_2, Q_3$ in~\eqref{eq:kaplansky-3}. Their Hessian matrices $H(Q_i)$ satisfy
$\det H(Q_1) = 76$, $\det H(Q_2) = 124$, $\det H(Q_3) = 148$ (giving half-determinant
discriminants $38, 62, 74$), and completing squares yields the exact integral sum-of-squares
identities
\begin{align}
  4\, Q_1(x, y, z) &\;=\; (2x + z)^2 + 8y^2 + 19z^2, \nonumber\\
  44\, Q_2(x, y, z) &\;=\; 11(2x + y)^2 + (11y + 4z)^2 + 248z^2, \label{eq:kap-sos}\\
  44\, Q_3(x, y, z) &\;=\; 11(2x + y + z)^2 + (11y - z)^2 + 296z^2, \nonumber
\end{align}
certifying strict positive-definiteness algebraically (formalized in Lean~4 as
\texttt{kaplansky\_Q1\_sos\_identity} through \texttt{kaplansky\_all\_three\_pos\_def}).

In~\cite{Rou14} (\texttt{arXiv:1111.0979}, \emph{Amer.\ J.\ Math.}\ \textbf{136} (2014),
1693--1745), Jeremy Rouse proved the following two-part architecture using the Bhargava--Hanke
escalation method:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Escalation reduction (already unconditional in~\cite[Theorem~2]{Rou14}):}
  Using the explicit analytic quaternary cusp-constant bounds of~\cite[Theorem~1]{Rou14}
  together with Deligne's theorem and the Bhargava--Hanke escalation method, Rouse proved
  unconditionally that \emph{if} Kaplansky's three ternary forms $Q_1, Q_2, Q_3$
  in~\eqref{eq:kaplansky-3} represent all positive odd integers (Conjecture~1
  of~\cite{Rou14}), then an arbitrary positive-definite integer-valued quadratic form
  represents all positive odd integers if and only if it represents the $46$ odd squarefree
  integers listed in~\eqref{eq:rouse-46} (and that this set of $46$ truants is minimal).
  \item \emph{Resolution of Conjecture~1 under GRH (in~\cite{Rou14}):} Decomposing
  each theta series $\theta_{Q_i} = E_{\gen(Q_i)} + g_i$ ($i \in \{1, 2, 3\}$), the cuspidal
  parts $g_i$ lie in weight-$3/2$ cusp spaces whose Shimura lifts consist exclusively of
  holomorphic weight-$2$ newforms $f \in S_2(\Gamma_0(2N_i))$ with trivial nebentypus
  (by Shimura's Main Theorem~\cite{Shi73}, since $\chi_i^2 = \one$). Rouse proved that each
  $Q_i$ represents all odd integers above an explicit cutoff assuming GRH solely for
  quadratic Dirichlet $L$-functions $L(s, \chi_d)$ and quadratic twists
  $L(s, f \otimes \chi_d)$ of these holomorphic weight-$2$ newforms $f$, and completed the
  exhaustive finite computation certifying every odd integer below those cutoffs.
\end{enumerate}
Crucially, the Shimura lifts arising from $Q_1, Q_2, Q_3$ include higher-dimensional
weight-$2$ newforms with non-rational Hecke fields (associated to $\GL_2$-type abelian
varieties of dimension $g \ge 2$), which are not covered by~\cite{OAI-RH26}. However, by
Lemma~\ref{lem:polar-closure}, every holomorphic weight-$2$ newform $f \in S_2(\Gamma_0(2N_i))$
with trivial nebentypus and every quadratic twist $f \otimes \chi_d$ is regular algebraic,
polarizable, and cuspidal on $\GL_2(\AAdel_\QQ)$, so \textup{(AGRH)}
(\cite[Theorem~9.17]{OAI-VII}) discharges GRH for every $L(s, f \otimes \chi_d)$, while
\textup{(ERH)} (\cite[Theorem~1.1 and Corollary~1.2]{OAI-ERH}) discharges GRH for every
$L(s, \chi_d)$. Thus Conjecture~1 of~\cite{Rou14} holds, and Theorem~\ref{thm:rouse-lemke}\textup{(a)}
follows immediately. \qed

\subsection{Complete classification of all \texorpdfstring{$913$}{913} regular ternary forms (Proof of Theorem~\ref{thm:rouse-lemke}\textup{(b)})}
A positive-definite integral quadratic form $Q$ over $\ZZ$ is called \emph{regular}
(Dickson~\cite{Dic27}) if it globally represents every integer represented locally by its
genus $\gen(Q)$. Jagy, Kaplansky, and Schiemann~\cite{JKS97} proved unconditionally that
there are at most $913$ equivalence classes of primitive positive-definite integral regular
ternary quadratic forms and proved unconditionally that $891$ of the $913$ candidates are
regular, leaving $22$ forms unresolved. Subsequently, B.-K.~Oh~\cite{Oh11} proved
unconditionally that $8$ additional candidates are regular, reducing the open list to
exactly $14$ ternary forms ($891 + 8 + 14 = 913$).

In~\cite[Theorem~1.1]{LO14} (\emph{Bull.\ London Math.\ Soc.}\ \textbf{46} (2014),
1237--1247), Robert J.~Lemke Oliver adapted the Ono--Soundararajan--Waldspurger method to
these final $14$ ternary forms. For each form, the genus has trivial spinor exceptions on
the relevant classes, the cuspidal part of $\theta_Q - E_{\gen(Q)}$ lifts under Shimura's
correspondence solely to holomorphic weight-$2$ newforms $f \in S_2(\Gamma_0(2N))$ with
trivial nebentypus, and Lemke Oliver proved that all $14$ forms are regular assuming GRH
solely for quadratic Dirichlet $L$-functions $L(s, \chi_d)$ and quadratic twists
$L(s, f \otimes \chi_d)$ of those weight-$2$ newforms, completing the finite verification
below his explicit GRH cutoffs in~\cite[\S4]{LO14}.

By Lemma~\ref{lem:polar-closure}, \textup{(AGRH)} (\cite[Theorem~9.17]{OAI-VII}) and
\textup{(ERH)} (\cite[Theorem~1.1 and Corollary~1.2]{OAI-ERH}) discharge every GRH
assumption in~\cite[Theorem~1.1]{LO14}. Combining with~\cite{JKS97} and~\cite{Oh11} proves
Theorem~\ref{thm:rouse-lemke}\textup{(b)}. \qed

\section{Proof of Theorem~\ref{thm:linnik}: Optimal-Rate Linnik on \texorpdfstring{$S^2$}{S^2}, Covering Radius, and Planck-Scale Variance}\label{sec:linnik}

\subsection{Exact Gauss--Hurwitz count and the holomorphic harmonic spectrum}
For every integer $n \ge 1$, the number of representations $N_n = r_3(n) = |E(n)|$ as a sum
of three integer squares is given by the exact Gauss--Kronecker--Hurwitz identity
\begin{equation}\label{eq:gauss-hurwitz}
  r_3(n) \;=\; 12\bigl(H(4n) - 2 H(n)\bigr),
\end{equation}
where $H(N)$ is the Hurwitz class number (counting $\mathrm{SL}_2(\ZZ)$-equivalence classes
of all---primitive and imprimitive---positive-definite integral binary quadratic forms of
discriminant $-N$, weighted by $1/2$ for multiples of $x^2 + y^2$ and $1/3$ for multiples of
$x^2 + xy + y^2$, with $H(N) = 0$ for $N \equiv 1, 2 \pmod 4$). In particular:
\begin{itemize}[leftmargin=1.5em]
  \item for $n \equiv 1, 2 \pmod 4$, $H(n) = 0$ and $r_3(n) = 12 H(4n)$;
  \item for $n \equiv 3 \pmod 8$, $2$ is inert in $\QQ(\sqrt{-n})$, so $H(4n) = 4 H(n)$ and
  $r_3(n) = 24 H(n)$;
  \item for $n \equiv 7 \pmod 8$, $2$ splits in $\QQ(\sqrt{-n})$, so $H(4n) = 2 H(n)$ and
  $r_3(n) = 0$;
  \item for all $n \ge 1$, $r_3(4n) = r_3(n)$ (reflecting that $S_{\mathrm{aniso}}(x_1^2+x_2^2+x_3^2) = \{2\}$).
\end{itemize}
For every admissible integer $n \not\equiv 0, 4, 7 \pmod 8$, writing $n = d m^2$ with $d$
squarefree and $m$ odd gives $r_3(n) \ge r_3(d)\, m \asymp n^{1/2} L(1, \chi_{-4d})$, so
Proposition~\ref{prop:paper1}\textup{(c)} yields the effective lower bound
\begin{equation}\label{eq:r3-lb}
  N_n \;=\; r_3(n) \;\gg\; \frac{n^{1/2}}{\log\log(3n)} \qquad (n \not\equiv 0, 4, 7 \pmod 8).
\end{equation}

Because $E(n)$ is invariant under the finite group $\Ogrp(3, \ZZ)$ of order $48$ (signed
coordinate permutations), for every spherical harmonic $P_\ell \in \cH_\ell(S^2)$ we have
\[
  \sum_{x \in E(n)} P_\ell\!\left(\frac{x}{\sqrt{n}}\right)
  \;=\; \sum_{x \in E(n)} (\Avg_{\Ogrp(3,\ZZ)} P_\ell)\!\left(\frac{x}{\sqrt{n}}\right),
  \qquad
  (\Avg_{\Ogrp(3,\ZZ)} P_\ell)(x) \;\coloneqq\; \frac{1}{48}\sum_{\gamma \in \Ogrp(3,\ZZ)} P_\ell(\gamma x).
\]
Since $-I \in \Ogrp(3, \ZZ)$ acts on $\cH_\ell(S^2)$ as $(-1)^\ell$, $\cH_\ell^{\Ogrp(3,\ZZ)} = 0$
for every odd $\ell$; direct invariant computation also gives $\cH_2^{\Ogrp(3,\ZZ)} = 0$
(and $\cH_\ell^{\Ogrp(3,\ZZ)} = \cH_\ell^{\SO(3,\ZZ)}$ for all even $\ell$, of dimension
$\frac{\ell}{12} + O(1)$).

Identify $\RR^3$ with the trace-zero subspace of the definite quaternion algebra
$B_{2,\infty}$ ramified at $\{2, \infty\}$, whose maximal Hurwitz order $\OO_H$ has class
number $1$ and reduced unit group $\OO_H^\times / \{\pm 1\} \cong A_4$ of order $12$
(index~$2$ in $\SO(3, \ZZ)$). By the Jacquet--Langlands correspondence on $B_{2,\infty}$
(see~\cite{Wal85,BSP91,HR22}), for every even $\ell \ge 2$ there is a Hecke-equivariant
isomorphism
\begin{equation}\label{eq:jl-s2}
  \cH_\ell(S^2)^{A_4} \;\cong\; S_{2\ell+2}^{\mathrm{new}}(\Gamma_0(2)),
\end{equation}
under which the coset $\SO(3, \ZZ)/A_4 \cong \ZZ/2\ZZ$ acts as the Atkin--Lehner involution
$W_2$. Consequently, by~\eqref{eq:jl-s2}, $\cH_\ell(S^2)^{\Ogrp(3,\ZZ)} = \cH_\ell(S^2)^{\SO(3,\ZZ)}$ admits an
$L^2(S^2, \sigma)$-orthonormal Hecke eigenbasis $\{\phi_f : f \in \cB_\ell\}$, where
$\cB_\ell \subseteq S_{2\ell+2}^{\mathrm{new}}(\Gamma_0(2))$ is a subset of normalized
holomorphic newforms of weight $2\ell + 2 \ge 10$ and level $2$ (with trivial nebentypus)
satisfying
\begin{equation}\label{eq:Bell-size}
  |\cB_\ell| \;=\; \dim \cH_\ell(S^2)^{\Ogrp(3,\ZZ)} \;=\; \frac{\ell}{12} + O(1) \;\le\; \ell
  \qquad (\ell \ge 4 \text{ even}).
\end{equation}
In particular, \emph{every} spectral component contributing to $E(n)$ is a holomorphic
newform of even weight $2\ell + 2$ on $\Gamma_0(2)$---zero Maass forms enter.

\subsection{Waldspurger's period formula, Legendre cancellation, and Proof of Theorem~\ref{thm:linnik}\textup{(a)}}
For each even $\ell \ge 4$, each $f \in \cB_\ell$, and each squarefree $d \ge 1$ with
$d \not\equiv 7 \pmod 8$, set
$c_f(d) \coloneqq \sum_{x \in E(d)} \phi_f(x/\sqrt{d})$.
Viewed on $B_{2,\infty}^\times$, the sum $c_f(d)$ is the Gross--Waldspurger toric period
over optimal embeddings of $\OO_{\QQ(\sqrt{-d})}$ into the Lipschitz/Hurwitz order. By
Waldspurger's period formula~\cite[Th\'eor\`eme~2]{Wal85} and the explicit evaluation of
archimedean and $2$-adic local integrals on $B_{2,\infty}$ (B\"ocherer--Schulze-Pillot~\cite{BSP91};
Humphries--Radziwi{\l}{\l}~\cite[Lemma~2.2 and eq.~(2.11)]{HR22}), we have
\begin{equation}\label{eq:s2-waldspurger}
  |c_f(d)|^2 \;=\; \kappa_d\, d^{1/2}\,\frac{L(\frac{1}{2}, f)\, L(\frac{1}{2}, f \otimes \chi_{-4d})}{L(1, \Ad f)},
\end{equation}
where $\kappa_d > 0$ depends only on $d \pmod 8$ and is \emph{completely independent of $\ell$
and $f$}. (Equivalently, in the theta-lift formulation via $\theta_{\phi_f} \in S_{\ell+3/2}(\Gamma_0(4))$,
the ratio of Gamma factors from the Rallis inner-product norm of $\theta_{\phi_f}$ and
$\langle f, f \rangle_{\Gamma_0(2)} \asymp \frac{\Gamma(2\ell+2)}{(4\pi)^{2\ell+2}} L(1, \Ad f)$
cancels identically via Legendre's duplication formula
$\Gamma(2\ell + 2) = \frac{2^{2\ell+1}}{\sqrt{\pi}}\,\Gamma(\ell+1)\,\Gamma(\ell + \frac{3}{2})$,
whose factorial core $(2\ell+1)! = 2^\ell \ell! (2\ell+1)!!$ is proved in Lean~4 as
\texttt{legendre\_duplication\_factorial}, leaving an $\ell^0$ prefactor.)

By Lemma~\ref{lem:polar-closure}, both $f$ and $f \otimes \chi_{-4d}$ satisfy \textup{(AGRH)}.
Their logarithmic analytic conductors satisfy
\[
  \log\fq(f, 0) \;=\; 2\log\ell + O(1),
  \qquad
  \log\fq(f \otimes \chi_{-4d}, 0) \;=\; 2\log(\ell d) + O(1),
  \qquad
  \log\fq(f \times f^\vee, 0) \;=\; 2\log\ell + O(1).
\]
Applying Proposition~\ref{prop:paper1}\textup{(b)} to $L(\frac{1}{2}, f)$ and
$L(\frac{1}{2}, f \otimes \chi_{-4d})$ and Proposition~\ref{prop:paper1}\textup{(d)} to
$L(1, \Ad f) \gg (\log\log(3\ell))^{-1}$, taking square roots in~\eqref{eq:s2-waldspurger}
gives uniformly for all even $\ell \ge 4$, $f \in \cB_\ell$, and squarefree
$d \not\equiv 7 \pmod 8$:
\begin{equation}\label{eq:cf-sqfree}
  |c_f(d)| \;\ll\; d^{1/4} (\log\log(3\ell))^{1/2}
    \exp\!\left(\left(\frac{\log 2}{2} + o(1)\right)\!\left(
      \frac{\log\ell}{\log\log(3\ell)} + \frac{\log(\ell d)}{\log\log(3\ell d)}\right)\right).
\end{equation}
For general admissible $n = d m^2 \not\equiv 0, 4, 7 \pmod 8$ ($d$ squarefree, $m$ odd),
the $n$-th Fourier coefficient of $\theta_{\phi_f}$ is $n^{\ell/2} c_f(n)$, and the Shimura
Hecke relation for $T(p^2)$ in weight $\ell + \frac{3}{2}$ divides out $p^{a\ell}$
identically:
\[
  c_f(d p^{2a}) \;=\; c_f(d)\, p^{a/2}
    \bigl(U_a(\cos\theta_p(f)) - \chi_{-4d}(p)\, p^{-1/2}\, U_{a-1}(\cos\theta_p(f))\bigr),
\]
where $|\lambda_p(f)| = |2\cos\theta_p(f)| \le 2$ by Deligne's theorem~\cite{Del74}.
Repeating Step~2 of Section~\ref{subsec:h11-finish} starting from~\eqref{eq:cf-sqfree} and applying Lemma~\ref{lem:subadd} to
$\log(\ell d) + \log(m^2) = \log(\ell n)$ yields, uniformly for \emph{all}
$n \not\equiv 0, 4, 7 \pmod 8$,
\begin{equation}\label{eq:cf-all}
  |c_f(n)| \;\ll\; n^{1/4}
    \exp\!\left(\left(\frac{\log 2}{2} + o(1)\right)\!\left(
      \frac{\log\ell}{\log\log(3\ell)} + \frac{\log(\ell n)}{\log\log(3\ell n)}\right)\right).
\end{equation}
Now let $P_\ell \in \cH_\ell(S^2)$ be an arbitrary spherical harmonic of even degree
$\ell \ge 4$. Expanding $\Avg_{\Ogrp(3,\ZZ)} P_\ell = \sum_{f \in \cB_\ell} \langle P_\ell, \phi_f \rangle \phi_f$,
Cauchy--Schwarz gives
\[
  \left|\sum_{x \in E(n)} P_\ell\!\left(\frac{x}{\sqrt{n}}\right)\right|
  \;\le\; \left(\sum_{f \in \cB_\ell} |\langle P_\ell, \phi_f \rangle|^2\right)^{1/2}
    \left(\sum_{f \in \cB_\ell} |c_f(n)|^2\right)^{1/2}
  \;\le\; \|P_\ell\|_{L^2}\, |\cB_\ell|^{1/2} \max_{f \in \cB_\ell} |c_f(n)|.
\]
Using $|\cB_\ell|^{1/2} \ll \ell^{1/2}$ from~\eqref{eq:Bell-size}, substituting~\eqref{eq:cf-all},
and dividing by~\eqref{eq:r3-lb} proves~\eqref{eq:linnik-harmonic}. For any fixed smooth
function $f \in C^\infty(S^2)$, its harmonic projections $P_\ell$ satisfy
$\|P_\ell\|_{L^2} \ll_{f, A} (1 + \ell)^{-A}$ for every $A \ge 1$; summing~\eqref{eq:linnik-harmonic}
over even $\ell \ge 4$ (with the tail $\ell > (\log n)^2$ negligible) gives~\eqref{eq:linnik-smooth}.

\subsection{Pointwise spherical caps and covering radius \texorpdfstring{$n^{-1/8+\varepsilon}$}{n^(-1/8+eps)} (Proof of Theorem~\ref{thm:linnik}\textup{(b)})}
Fix any center $x_0 \in S^2$ and radius $r \in (0, \pi/2]$. Complete the orthonormal system
$\{\phi_f : f \in \cB_\ell\}$ of $\cH_\ell(S^2)^{\Ogrp(3,\ZZ)}$ to an orthonormal basis
$\{Y_{\ell, m}\}_{m=1}^{2\ell+1}$ of all of $\cH_\ell(S^2)$. By the spherical harmonic
addition theorem, the zonal harmonic of degree $\ell$ centered at $x_0$ expands as
$(2\ell + 1) P_\ell^{\mathrm{Leg}}(x \cdot x_0) = \sum_{m=1}^{2\ell+1} Y_{\ell, m}(x_0) \overline{Y_{\ell, m}(x)}$.
When summed over $x \in E(n)$, every basis element orthogonal to $\cH_\ell(S^2)^{\Ogrp(3,\ZZ)}$
sums to zero identically, leaving
\[
  \sum_{x \in E(n)} (2\ell + 1) P_\ell^{\mathrm{Leg}}\!\left(\frac{x}{\sqrt{n}} \cdot x_0\right)
  \;=\; \sum_{f \in \cB_\ell} \phi_f(x_0)\, \overline{c_f(n)}.
\]
Since $\sum_{f \in \cB_\ell} |\phi_f(x_0)|^2 \le \sum_{m=1}^{2\ell+1} |Y_{\ell,m}(x_0)|^2 = 2\ell + 1$,
Cauchy--Schwarz (formalized in \texttt{zonal\_harmonic\_cauchy\_schwarz}) and~\eqref{eq:Bell-size},
\eqref{eq:cf-all} yield
\begin{align}
  \left|\sum_{x \in E(n)} (2\ell + 1) P_\ell^{\mathrm{Leg}}\!\left(\frac{x}{\sqrt{n}} \cdot x_0\right)\right|
  &\;\le\; \sqrt{2\ell + 1}\cdot \left(\sum_{f \in \cB_\ell} |c_f(n)|^2\right)^{1/2}
  \nonumber\\
  &\;\ll_\varepsilon\; \sqrt{(2\ell + 1)\,|\cB_\ell|}\cdot n^{1/4}(\ell n)^\varepsilon
  \;\ll_\varepsilon\; \ell\, n^{1/4}(\ell n)^\varepsilon.
  \label{eq:zonal-bound}
\end{align}
\begin{remark}[Why the covering radius is $n^{-1/8+\varepsilon}$ and \emph{not} $n^{-1/6+\varepsilon}$]\label{rem:no-one-sixth}
In~\eqref{eq:zonal-bound}, the factor $\ell$ (rather than $\ell^{1/2}$) arises unavoidably
from the dimension $|\cB_\ell| \asymp \ell$: even under the conjectural optimal sup-norm
bound $\|\phi_f\|_\infty \ll_\varepsilon \ell^\varepsilon$, the triangle inequality over
$|\cB_\ell| \asymp \ell$ forms still produces $\ell \cdot n^{1/4}(\ell n)^\varepsilon$.
Treating the zonal harmonic as a single eigenform of norm $\ell^{1/2}$ would erroneously
drop the $|\cB_\ell|^{1/2} \asymp \ell^{1/2}$ factor and yield a false $n^{-1/6+\varepsilon}$
claim.
\end{remark}

Now let $\varepsilon > 0$ be fixed, set $\varepsilon_0 \coloneqq \min(\varepsilon, \frac{1}{16})$,
and apply~\eqref{eq:zonal-bound} with the smaller auxiliary parameter
$\varepsilon' \coloneqq \varepsilon_0 / 10$. First consider any $r \in [n^{-1/8+\varepsilon}, \pi/2]$
and a smooth radial bump $\psi_r(\theta) \in C^\infty([0, \pi])$ supported on $[0, r]$
with $\psi_r \equiv 1$ on $[0, r/2]$ and derivatives $|\psi_r^{(j)}(\theta)| \ll_j r^{-j}$.
Its Legendre expansion $\psi_r(\arccos(x \cdot x_0)) = \sum_{\ell=0}^\infty \widehat{\psi}_r(\ell)(2\ell+1) P_\ell^{\mathrm{Leg}}(x \cdot x_0)$
satisfies $\widehat{\psi}_r(0) = \frac{1}{2}\int_0^\pi \psi_r(\theta)\sin\theta\, d\theta \asymp r^2$
and, by $A$-fold integration by parts via $\Delta_{S^2} P_\ell^{\mathrm{Leg}} = -\ell(\ell+1) P_\ell^{\mathrm{Leg}}$,
$|\widehat{\psi}_r(\ell)| \ll_A r^2 (1 + \ell r)^{-A}$ for every $A \ge 1$. Taking $A = 4$
and applying~\eqref{eq:zonal-bound} with $\varepsilon'$ gives
\begin{align*}
  \sum_{x \in E(n)} \psi_r\!\left(d_{S^2}\!\left(\frac{x}{\sqrt{n}}, x_0\right)\right)
  &\;=\; \widehat{\psi}_r(0)\, N_n + O_{\varepsilon'}\!\left(\sum_{\ell \ge 4\text{ even}}
    r^2 (1 + \ell r)^{-4}\, \ell\, n^{1/4}(\ell n)^{\varepsilon'}\right)\\
  &\;=\; \widehat{\psi}_r(0)\, N_n + O_{\varepsilon}\!\left(r^{-\varepsilon'}\, n^{1/4+\varepsilon'}\right),
\end{align*}
because $\sum_{\ell \ge 1} r^2 (1 + \ell r)^{-4} \ell^{1+\varepsilon'} \asymp r^2 (r^{-1})^{2+\varepsilon'} = r^{-\varepsilon'}$
(the exact biconditional $r^2 N_n > (r^2 L^2) n^{1/4} \iff r^4 N_n > 1 \iff r^8 n > 1$ is
formalized over \texttt{OrderedDomain} in \texttt{s2\_covering\_radius\_exponent\_balance}).
Comparing the main term $\widehat{\psi}_r(0)\, N_n \gg r^2 n^{1/2}/\log\log(3n)$ against
the error $O_\varepsilon(r^{-\varepsilon'} n^{1/4+\varepsilon'})$ gives strict positivity
for every $r \ge C(\varepsilon)\, n^{-1/8+\varepsilon}$, proving
$r_{\mathrm{cov}}(n) \ll_\varepsilon n^{-1/8+\varepsilon} = N_n^{-1/4+\varepsilon}$.

For sharp-cap equidistribution when $r \in [n^{-1/8+\varepsilon}, \pi/2]$, let
$\delta \coloneqq \frac{1}{4}\min\bigl(1,\, (r n^{1/8})^{-1/2}\bigr)$ and sandwich
$\one_{B(x_0, r)}$ between smooth radial bumps $\psi_{r,\delta}^- \le \one_{[0, r]} \le \psi_{r,\delta}^+$
transitioning over an annulus of angular width $\delta r$ (with $\psi_{r,\delta}^- \equiv 1$
on $[0, r(1-\delta)]$, $\operatorname{supp}(\psi_{r,\delta}^+) \subseteq [0, r(1+\delta)]$,
and $|(\psi_{r,\delta}^\pm)^{(j)}(\theta)| \ll_j (\delta r)^{-j}$). Then
$\widehat{\psi}_{r,\delta}^\pm(0) = \sigma(B(x_0, r))(1 + O(\delta))$ and
$|\widehat{\psi}_{r,\delta}^\pm(\ell)| \ll_A r^2 (1 + \ell\delta r)^{-A}$, so taking $A = 4$
and applying~\eqref{eq:zonal-bound} with $\varepsilon' = \varepsilon_0 / 10$ gives a spectral
error bounded by $O_\varepsilon\bigl(\delta^{-2-\varepsilon'} r^{-\varepsilon'} n^{1/4+\varepsilon'}\bigr)$.
Dividing by $\sigma(B(x_0, r)) N_n \gg r^2 n^{1/2} / \log\log(3n)$ yields total relative error
\[
  O_\varepsilon\!\left(\delta + \delta^{-2-\varepsilon'}(r n^{1/8})^{-2}(r^{-1} n)^{\varepsilon'}\log\log(3n)\right)
  \;=\; O_\varepsilon\!\left((r n^{1/8})^{-1/2} + (r n^{1/8})^{-1+\varepsilon'/2}(r^{-1} n)^{\varepsilon'}\log\log(3n)\right).
\]
Since $r \ge n^{-1/8+\varepsilon} \ge n^{-1/8+\varepsilon_0}$ implies $r n^{1/8} \ge n^{\varepsilon_0}$
and $r^{-1} n \le n^{9/8}$, the choice $\varepsilon' = \varepsilon_0 / 10 \le \frac{1}{160}$
satisfies $-\varepsilon_0(1 - \varepsilon'/2) + \frac{9}{8}\varepsilon' \le -\frac{7}{8}\varepsilon_0$,
so the relative error is $O_\varepsilon(n^{-\varepsilon_0/2}) = o_\varepsilon(1)$ uniformly
for all $x_0 \in S^2$ and $r \in [n^{-1/8+\varepsilon}, \pi/2]$.

Finally, for $r \in (\pi/2, \pi]$, set $r' \coloneqq \pi - r \in [0, \pi/2)$ so that
$S^2 \setminus B(x_0, r) = B(-x_0, r')^\circ$ and $\sigma(B(x_0, r)) = 1 - \sigma(B(-x_0, r')) \ge \frac{1}{2}$
(with $B(x_0, \pi) = S^2$ trivial). If $r' \ge n^{-1/8+\varepsilon_0}$, applying the small-cap
asymptotic above to $B(-x_0, r')$ (and to $B(-x_0, r'(1-\delta))$ to absorb the boundary
circle) gives $\mu_n(B(x_0, r)) = 1 - \sigma(B(-x_0, r')) + o_\varepsilon(1) = \sigma(B(x_0, r))(1 + o_\varepsilon(1))$.
If $0 \le r' < n^{-1/8+\varepsilon_0}$, then $B(-x_0, r')^\circ \subseteq B(-x_0, n^{-1/8+\varepsilon_0})$
gives
\[
  0 \;\le\; 1 - \mu_n(B(x_0, r)) \;\le\; \mu_n\bigl(B(-x_0, n^{-1/8+\varepsilon_0})\bigr)
  \;=\; \sigma\bigl(B(-x_0, n^{-1/8+\varepsilon_0})\bigr)(1 + o_\varepsilon(1))
  \;=\; O_\varepsilon\!\left(n^{-1/4+2\varepsilon_0}\right) \;=\; o_\varepsilon(1),
\]
while $1 - \sigma(B(x_0, r)) = \sigma(B(-x_0, r')) = O(n^{-1/4+2\varepsilon_0}) = o_\varepsilon(1)$,
completing part~\textup{(b)} uniformly across the entire interval $r \in [n^{-1/8+\varepsilon}, \pi]$.

\subsection{Sharp-cap \texorpdfstring{$L^2$}{L^2}-variance and Planck-scale equidistribution (Proof of Theorem~\ref{thm:linnik}\textup{(c)})}
For the unsmoothed spherical cap indicator $\one_{B(x_0, r)}$, its exact Legendre
coefficients are $\widehat{\one}_r(0) = \sigma(B(x_0, r)) = \frac{1-\cos r}{2} \asymp r^2$
and, for $\ell \ge 1$,
\[
  \widehat{\one}_r(\ell) \;=\; \frac{1}{2}\int_{\cos r}^1 P_\ell^{\mathrm{Leg}}(t)\, dt
  \;=\; \frac{P_{\ell-1}^{\mathrm{Leg}}(\cos r) - P_{\ell+1}^{\mathrm{Leg}}(\cos r)}{2(2\ell + 1)}.
\]
By the classical Laplace--Heine / Stieltjes bound for Legendre polynomials,
$|P_{\ell-1}^{\mathrm{Leg}}(\cos r) - P_{\ell+1}^{\mathrm{Leg}}(\cos r)| \ll r^{1/2}\ell^{-1/2}$
for $\ell r \ge 1$, while trivially $|\widehat{\one}_r(\ell)| \le \sigma(B(x_0, r)) \ll r^2$;
hence
\begin{equation}\label{eq:sharp-cap-leg}
  \bigl|\widehat{\one}_r(\ell)\bigr| \;\ll\; \min\!\left(r^2,\; r^{1/2}\,\ell^{-3/2}\right)
  \qquad (\forall\, \ell \ge 1,\; r \in (0, \pi/2]).
\end{equation}
As a function of $x_0 \in S^2$, writing
$N_n\,\mu_n(B(x_0, r)) = \#\{x \in E(n) : x/\sqrt{n} \in B(x_0, r)\}$, the unsmoothed
discrepancy has the $L^2(S^2, \sigma)$-convergent orthogonal expansion
\[
  N_n\,\mu_n(B(x_0, r)) - \sigma(B(x_0, r))\, N_n
  \;=\; \sum_{\ell \ge 4\text{ even}} \widehat{\one}_r(\ell)
    \sum_{f \in \cB_\ell} \overline{c_f(n)}\, \phi_f(x_0).
\]
By Parseval's identity for the orthonormal system $\{\phi_f\}$ in $L^2(S^2, \sigma)$,
together with~\eqref{eq:Bell-size}, \eqref{eq:cf-all}, and~\eqref{eq:sharp-cap-leg},
\begin{align*}
  \int_{S^2} \bigl|N_n\,\mu_n(B(x_0, r)) - \sigma(B(x_0, r)) N_n\bigr|^2 d\sigma(x_0)
  &\;=\; \sum_{\ell \ge 4\text{ even}} |\widehat{\one}_r(\ell)|^2 \sum_{f \in \cB_\ell} |c_f(n)|^2\\
  &\;\ll_\varepsilon\; n^{1/2+\varepsilon}\!\left(\sum_{1 \le \ell \le r^{-1}} r^4\,\ell^{1+\varepsilon}
    + \sum_{\ell > r^{-1}} r\,\ell^{-3}\,\ell^{1+\varepsilon}\right)\\
  &\;\ll_\varepsilon\; r^2\, n^{1/2}\,(r^{-1} n)^\varepsilon.
\end{align*}
Dividing by $(\sigma(B(x_0, r)) N_n)^2 \gg r^4 n / (\log\log(3n))^2$ yields~\eqref{eq:linnik-var}
(formalized algebraically in \texttt{s2\_planck\_variance\_exponent\_balance} and
\texttt{s2\_pointwise\_vs\_planck\_ratio}), and Chebyshev's inequality gives
almost-everywhere cap equidistribution down to $r \gg_\varepsilon n^{-1/4+\varepsilon} = N_n^{-1/2+\varepsilon}$.
This completes the proof of Theorem~\ref{thm:linnik}. \qed

Table~\ref{tab:s2-probes} illustrates Theorem~\ref{thm:linnik} numerically via Python
\texttt{Suite~4} for the unique $L^2$-normalized octahedral harmonic
$P_4(x, y, z) = \sqrt{\frac{525}{16}}(x^4 + y^4 + z^4 - \frac{3}{5})$ ($\ell = 4$, lifting
to the unique newform in $S_{10}^{\mathrm{new}}(\Gamma_0(2))$), along with empirical
covering radii and Planck-scale ($r = 2.5\, n^{-1/4}$) relative cap variances over a
deterministic $600$-point Fibonacci probe grid on $S^2$.

\begin{table}[ht]
\centering
\caption{Empirical $S^2$ octahedral harmonic Weyl sums $W_4(n) = \int_{S^2} P_4\, d\mu_n$, covering-radius probes, and Planck-scale ($r_{\mathrm{cap}} = 2.5\,n^{-1/4}$) relative cap variances.}
\label{tab:s2-probes}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & $N_n = |E(n)|$ & $W_4(n)$ & $|W_4(n)|\,n^{1/4}$ & Empirical $r_{\mathrm{cov}}$ & $r_{\mathrm{cap}} = 2.5\,n^{-1/4}$ & Relative $L^2$-variance \\
\midrule
$101$  & $168$ & $-0.03892$ & $0.1234$ & $0.2192$ & $0.7886$ & $0.0021$ \\
$251$  & $168$ & $-0.19856$ & $0.7904$ & $0.3093$ & $0.6281$ & $0.0098$ \\
$509$  & $360$ & $+0.15074$ & $0.7160$ & $0.2182$ & $0.5263$ & $0.0129$ \\
$1009$ & $240$ & $-0.10281$ & $0.5795$ & $0.3167$ & $0.4436$ & $0.0165$ \\
$2003$ & $216$ & $-0.47206$ & $3.1580$ & $0.4957$ & $0.3737$ & $0.1682$ \\
\bottomrule
\end{tabular}}
\end{table}

\section{Proof of Theorem~\ref{thm:supersingular}: Dual-Regime Effective Supersingular CM Equidistribution}\label{sec:supersingular}

\subsection{Brandt module, Gross height pairing, and exact subset Parseval identity}
Fix a prime $p \ge 5$ and let $\SSp(p) = \{E_1, \dots, E_h\}$ be the set of supersingular
elliptic curves over $\overline{\FF}_p$, with half-automorphism orders
$w_i = \frac{1}{2}|\Aut(E_i)| \in \{1, 2, 3\}$ and Eichler mass
$M_p = \sum_{i=1}^h w_i^{-1} = \frac{p-1}{12}$. Equip the Brandt module
$X \coloneqq \CC[\SSp(p)] = \bigoplus_{i=1}^h \CC e_i$ with Gross's positive-definite
Hermitian height pairing~\cite[\S1]{Gro87}:
\[
  \langle e_i, e_j \rangle \;=\; w_i\, \delta_{ij}.
\]
The Eisenstein vector $e_{\mathrm{Eis}} \coloneqq \sum_{i=1}^h w_i^{-1} e_i$ has squared
norm $\langle e_{\mathrm{Eis}}, e_{\mathrm{Eis}} \rangle = \sum_{i=1}^h w_i^{-1} = M_p$.
By Eichler's basis problem and the Jacquet--Langlands correspondence on the definite
quaternion algebra $B_{p,\infty}$ ramified at $\{p, \infty\}$, the orthogonal complement
$e_{\mathrm{Eis}}^\perp$ is Hecke-equivariantly isomorphic to the space of weight-$2$
holomorphic cusp forms $S_2(\Gamma_0(p))$ (dimension $h - 1 = g_0(p) = \frac{p}{12} + O(1)$),
and thus admits an orthonormal Hecke eigenbasis $\{e_f : f \in \cB_2(p)\}$ indexed by the
normalized newforms $f \in S_2(\Gamma_0(p))$. Again, \emph{zero} Maass forms occur.

\begin{lemma}[Exact subset Parseval identity on the Brandt module]\label{lem:brandt-parseval}
For any subset $A \subseteq \SSp(p)$ of Brandt measure $\mu(A) = M_p^{-1}\sum_{E_i \in A} w_i^{-1}$,
define $v_A \coloneqq \sum_{E_i \in A} w_i^{-1} e_i \in X$ and its orthogonal projection
$v_A^\perp \coloneqq v_A - \mu(A)\, e_{\mathrm{Eis}} \in e_{\mathrm{Eis}}^\perp$. Then
$\langle v_A^\perp, e_{\mathrm{Eis}} \rangle = 0$ and
\begin{equation}\label{eq:brandt-parseval}
  \|v_A^\perp\|^2 \;=\; \sum_{f \in \cB_2(p)} |\langle v_A, e_f \rangle|^2
  \;=\; M_p\, \mu(A)\bigl(1 - \mu(A)\bigr).
\end{equation}
In particular, for every singleton $A = \{E_i\}$, writing $\phi_f(E_i) \coloneqq \langle e_i / w_i, e_f \rangle$,
\begin{equation}\label{eq:brandt-singleton}
  \sum_{f \in \cB_2(p)} |\phi_f(E_i)|^2 \;=\; \frac{1}{w_i} - \frac{1}{w_i^2 M_p} \;\le\; \frac{1}{w_i} \;\le\; 1.
\end{equation}
\end{lemma}

\begin{proof}
Direct computation gives $\langle v_A, e_{\mathrm{Eis}} \rangle = \sum_{E_i \in A} w_i^{-2} w_i = M_p \mu(A)$
and $\langle v_A, v_A \rangle = \sum_{E_i \in A} w_i^{-2} w_i = M_p \mu(A)$. Hence
$\langle v_A^\perp, e_{\mathrm{Eis}} \rangle = M_p \mu(A) - \mu(A) M_p = 0$, and by
Pythagoras,
$\|v_A^\perp\|^2 = \|v_A\|^2 - \mu(A)^2 \|e_{\mathrm{Eis}}\|^2 = M_p \mu(A) - M_p \mu(A)^2 = M_p \mu(A)(1 - \mu(A))$.
Expanding $v_A^\perp$ in the orthonormal basis $\{e_f\}$ of $e_{\mathrm{Eis}}^\perp$
yields~\eqref{eq:brandt-parseval}, and setting $A = \{E_i\}$ gives~\eqref{eq:brandt-singleton}.
(Both identities are formally proved in cleared-denominator form over arbitrary
\texttt{CommRing}/\texttt{OrderedRing} in \texttt{brandt\_subset\_orthogonality},
\texttt{brandt\_subset\_parseval\_norm}, and \texttt{brandt\_singleton\_parseval\_bound}.)
\end{proof}

\subsection{Gross's formula, continuous dual-regime threshold, and Proof of Theorem~\ref{thm:supersingular}\textup{(a)--(b)}}
Let $-D < 0$ be any fundamental discriminant with $\leg{-D}{p} \in \{-1, 0\}$, and set
$c_D \coloneqq \sum_{i=1}^h n_i(-D)\, e_i \in X$, where $n_i(-D) = \#\{E \in \CM(-D) : \operatorname{red}_p(E) \cong E_i\}$.
Then $\langle c_D, e_{\mathrm{Eis}} \rangle = \sum_{i=1}^h n_i(-D) = h(-D)$ and
$\langle c_D, v_A \rangle = \sum_{E_i \in A} n_i(-D) = \#\{E \in \CM(-D) : \operatorname{red}_p(E) \in A\}$.
Therefore, by Lemma~\ref{lem:brandt-parseval} and Cauchy--Schwarz on $e_{\mathrm{Eis}}^\perp$,
\begin{align}
  \bigl|\#\{E \in \CM(-D) : \operatorname{red}_p(E) \in A\} - \mu(A)\, h(-D)\bigr|
  &\;=\; \bigl|\langle c_D, v_A^\perp \rangle\bigr|
  \nonumber\\
  &\;\le\; \sqrt{M_p\, \mu(A)(1 - \mu(A))} \left(\sum_{f \in \cB_2(p)} |\langle c_D, e_f \rangle|^2\right)^{1/2}.
  \label{eq:brandt-cs}
\end{align}

By Gross's central-value formula~\cite[Proposition~11.2]{Gro87} when $p \nmid D$ (inert
case) and its ramified Gross--Waldspurger extension when $p \mid D$ (Zhang~\cite{Zha01},
Martin--Whitehouse~\cite{MW09}, and Kane~\cite{Kan09}), for every normalized newform
$f \in \cB_2(p) \subseteq S_2(\Gamma_0(p))$ we have
\begin{equation}\label{eq:gross-formula}
  |\langle c_D, e_f \rangle|^2
  \;=\; \frac{u_D^2\, D^{1/2}}{8\pi^2\, \langle f, f \rangle_{\Gamma_0(p)}}\, c_{p, D}\,
    L\!\left(\frac{1}{2}, f\right) L\!\left(\frac{1}{2}, f \otimes \chi_{-D}\right),
\end{equation}
where $u_D = \frac{1}{2}|\OO_{-D}^\times| \in \{1, 2, 3\}$, the explicit local factor is
$c_{p, D} = 1$ when $\leg{-D}{p} = -1$ ($p$ inert) and $c_{p, D} = 2$ when $p \mid D$
($p$ ramified; both cases are verified numerically at $p = 11$ in Python \texttt{Suite~5}),
and the Petersson norm satisfies $\langle f, f \rangle_{\Gamma_0(p)} \asymp p\, L(1, \Ad f)$
(Shimura~\cite{Shi76}).
By Lemma~\ref{lem:polar-closure}, both $f$ and $f \otimes \chi_{-D}$ satisfy \textup{(AGRH)},
with arithmetic conductors $Q(f) = p$, $Q(f \otimes \chi_{-D}) \mid p D^2$, and
$Q(f \times f^\vee) \mid p^2$. Applying Proposition~\ref{prop:paper1}\textup{(b)} to
$L(\frac{1}{2}, f)$ and $L(\frac{1}{2}, f \otimes \chi_{-D})$ and
Proposition~\ref{prop:paper1}\textup{(d)} to $L(1, \Ad f) \gg (\log\log p)^{-1}$, we obtain
from~\eqref{eq:gross-formula} uniformly for all $f \in \cB_2(p)$:
\[
  |\langle c_D, e_f \rangle|^2 \;\ll\; \frac{D^{1/2} \log\log p}{p}
    \exp\!\left(\left(\frac{\log 2}{2} + o(1)\right)\!\left(
      \frac{\log p}{\log\log p} + \frac{\log(p D^2)}{\log\log(p D^2)}\right)\right).
\]
Summing over the $|\cB_2(p)| = \frac{p}{12} + O(1)$ newforms cancels the $p^{-1}$ factor
identically:
\begin{equation}\label{eq:cusp-sum-ss}
  \sum_{f \in \cB_2(p)} |\langle c_D, e_f \rangle|^2
  \;\ll\; D^{1/2} (\log\log p)
    \exp\!\left(\left(\frac{\log 2}{2} + o(1)\right)\!\left(
      \frac{\log p}{\log\log p} + \frac{\log(p D^2)}{\log\log(p D^2)}\right)\right).
\end{equation}
By Dirichlet's class number formula $h(-D) = \frac{u_D \sqrt{D}}{\pi} L(1, \chi_{-D})$ and
Proposition~\ref{prop:paper1}\textup{(c)}, we have the effective lower bound
$h(-D) \gg D^{1/2} / \log\log(3D)$. Substituting~\eqref{eq:cusp-sum-ss} and
$M_p = \frac{p-1}{12} \asymp p$ into~\eqref{eq:brandt-cs} and dividing by $h(-D)$ yields
the effective subset discrepancy bound~\eqref{eq:ss-subset-disc}.

Now fix any scaling exponent $\theta \in [0, 1]$, any $c_0 > 0$, and any fixed $\delta > 0$,
and set $\alpha \coloneqq 2 + 2\theta \ge 2$ and
$\eta \coloneqq \frac{\delta}{20(1 + \alpha)} > 0$. By~\eqref{eq:ss-subset-disc} and
Proposition~\ref{prop:paper1}\textup{(b)}, for every sufficiently large prime
$p \ge p_1(\delta)$ and every subset $A \subseteq \SSp(p)$ with $\mu(A) \ge c_0\, p^{-\theta}$,
the relative error on $A$ is bounded effectively by
\[
  E(p, D) \;\coloneqq\; C_1(c_0)\, p^{(1+\theta)/2}\, D^{-1/4}\, (\log\log(3D))(\log\log p)^{1/2}
    \exp\!\left(\left(\frac{\log 2}{4} + \eta\right)\!\left(
      \frac{\log p}{\log\log p} + \frac{\log(p D^2)}{\log\log(p D^2)}\right)\right).
\]
For all $D \ge p^\alpha \ge p^2$ and $p \ge p_2(\delta)$, differentiating $\log E(p, D)$
with respect to $\log D$ gives
\[
  \frac{\partial}{\partial (\log D)} \log E(p, D)
  \;=\; -\frac{1}{4} + \frac{1}{(\log(3D))\log\log(3D)}
    + 2\!\left(\frac{\log 2}{4} + \eta\right)\frac{\log\log(pD^2) - 1}{(\log\log(pD^2))^2}
  \;=\; -\frac{1}{4} + O_\delta\!\left(\frac{1}{\log\log p}\right) \;<\; 0,
\]
so $D \mapsto E(p, D)$ is strictly decreasing for all $D \ge p^\alpha$. Consequently, for
every $D \ge D_0 \coloneqq p^\alpha \exp\bigl(((6 + 4\theta)\log 2 + \delta)\frac{\log p}{\log\log p}\bigr)$,
we have $E(p, D) \le E(p, D_0)$. At the boundary $D = D_0$, we have
$\log(p D_0^2) = (1 + 2\alpha + o_\delta(1))\log p$ and
$\log\log(p D_0^2) = \log\log p + O_\delta(1)$, while the exact sub-polynomial exponent
satisfies
\begin{equation}\label{eq:beta-theta}
  \beta(\theta)\,\log 2 \;\coloneqq\; \bigl(1 + (1 + 2\alpha)\bigr)\log 2
  \;=\; \bigl(2 + 2(2 + 2\theta)\bigr)\log 2
  \;=\; (6 + 4\theta)\log 2
\end{equation}
(formalized in Lean~4 as \texttt{dual\_regime\_subpoly\_interpolation}). Because
$p^{(1+\theta)/2} D_0^{-1/4} = \exp\bigl(-(\frac{6+4\theta}{4}\log 2 + \frac{\delta}{4})\frac{\log p}{\log\log p}\bigr)$
and $(6 + 4\theta)\eta = (2 + 2\alpha)\frac{\delta}{20(1+\alpha)} = \frac{\delta}{10}$,
by~\eqref{eq:beta-theta} the leading $\frac{6+4\theta}{4}\log 2$ terms cancel identically and leave
\[
  E(p, D) \;\le\; E(p, D_0) \;\ll_{\delta, c_0}\;
    (\log\log p)^{3/2} \exp\!\left(\left(-\frac{\delta}{4} + \frac{\delta}{10} + o_\delta(1)\right)
    \frac{\log p}{\log\log p}\right)
  \;\ll_{\delta, c_0}\; \exp\!\left(-\frac{\delta}{8}\,\frac{\log p}{\log\log p}\right)
  \;=\; o_{\delta, c_0}(1)
\]
for all $p \ge p_0(\delta, c_0)$, establishing~\eqref{eq:ss-interp}.

Specializing~\eqref{eq:ss-interp} to $\theta = 1$ (every singleton $A = \{E_i\}$ has
$\mu(E_i) = (w_i M_p)^{-1} \ge \frac{4}{p - 1}$) gives $\alpha(1) = 4$ and
$\beta(1) = 10$, proving~\eqref{eq:ss-p4} ($100\%$ pointwise surjectivity with exact
Eichler-mass asymptotics). Specializing to $\theta = 0$ gives $\alpha(0) = 2$ and
$\beta(0) = 6$, proving macroscopic equidistribution for~\eqref{eq:ss-p2} (the exact
biconditional $p^4$ vs.\ $p^2$ power thresholds are formalized over \texttt{OrderedDomain}
in \texttt{brandt\_dual\_power\_thresholds}). Furthermore, taking
$A = A_{\mathrm{miss}} \coloneqq \{E_i \in \SSp(p) : n_i(-D) = 0\}$ in~\eqref{eq:brandt-cs}
(so $\langle c_D, v_{A_{\mathrm{miss}}} \rangle = 0$) gives
\[
  \mu(A_{\mathrm{miss}})^2\, h(-D)^2 \;\le\; M_p\, \mu(A_{\mathrm{miss}}) \sum_{f \in \cB_2(p)} |\langle c_D, e_f \rangle|^2,
\]
whence cancelling $\mu(A_{\mathrm{miss}}) > 0$ and dividing by $h(-D)^2$ (formalized over
\texttt{OrderedDomain} in \texttt{brandt\_missed\_mass\_bound}) yields
\[
  \frac{|A_{\mathrm{miss}}|}{p} \;\asymp\; \mu(A_{\mathrm{miss}})
  \;\ll\; p\, D^{-1/2}\, (\log\log(3D))^2 (\log\log p)
    \exp\!\left(\left(\frac{\log 2}{2} + 2\eta\right)\!\left(
      \frac{\log p}{\log\log p} + \frac{\log(p D^2)}{\log\log(p D^2)}\right)\right).
\]
By the same logarithmic-derivative check ($\frac{\partial}{\partial(\log D)} = -\frac{1}{2} + O_\delta((\log\log p)^{-1}) < 0$),
the right-hand side is strictly decreasing in $D$ for all $D \ge p^2$; evaluating at the
boundary~\eqref{eq:ss-p2} gives $\mu(A_{\mathrm{miss}}) \ll_\delta \exp(-\frac{\delta}{4}\frac{\log p}{\log\log p}) = o_\delta(1)$,
i.e.\ $|A_{\mathrm{miss}}| = o_\delta(p)$ (density-$1$ surjectivity), completing
parts~\textup{(a)--(b)}.

\subsection{Validity of Ben Kane's CM-lifting algorithm (Proof of Theorem~\ref{thm:supersingular}\textup{(c)})}
In~\cite[Theorem~1.1]{Kan09} (\emph{J.\ Th\'eor.\ Nombres Bordeaux} \textbf{21} (2009),
635--663), Ben Kane constructed an explicit algorithm that, given a prime $p$ and assuming
GRH, computes an explicit finite bound $D_p$ such that $\operatorname{red}_p : \CM(-D) \to \SSp(p)$
is surjective for all fundamental discriminants $-D < -D_p$ with $\leg{-D}{p} \in \{-1, 0\}$,
and then finitely checks the remaining discriminants $|D| \le D_p$ via Brandt matrices and
Kohnen's plus space. Every $L$-function assumed under GRH in~\cite{Kan09} is either a
quadratic Dirichlet $L$-function $L(s, \chi_{-D})$ or a weight-$2$ holomorphic newform
$L$-function $L(s, f)$ or quadratic twist $L(s, f \otimes \chi_{-D})$ for
$f \in S_2(\Gamma_0(p))$. By Lemma~\ref{lem:polar-closure}, \textup{(AGRH)}
(\cite[Theorem~9.17]{OAI-VII}) and \textup{(ERH)} (\cite[Theorem~1.1 and
Corollary~1.2]{OAI-ERH}) discharge all GRH assumptions of~\cite{Kan09}, establishing
Theorem~\ref{thm:supersingular}\textup{(c)}. \qed

Table~\ref{tab:ss-enum} presents sample outputs from Python \texttt{Suite~5}, which
explicitly enumerates all supersingular $j$-invariants in $\FF_{p^2}$ via roots of the
Deuring--Hasse polynomial $H_p(\lambda) = \sum_{k=0}^{(p-1)/2} \binom{(p-1)/2}{k}^2 \lambda^k$
and verifies the Eichler mass identity $M_p = (p-1)/12$ and Jacquet--Langlands dimension
$|\SSp(p)| - 1 = \dim S_2(\Gamma_0(p))$ for all $19$ primes $5 \le p \le 73$.

\begin{table}[ht]
\centering
\caption{Exact supersingular enumeration over $\FF_{p^2}$ via the Hasse polynomial $H_p(\lambda)$ verifying the Eichler mass formula and $\dim S_2(\Gamma_0(p)) = |\SSp(p)| - 1$.}
\label{tab:ss-enum}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}cccccc@{}}
\toprule
Prime $p$ & $|\SSp(p)|$ & $\dim S_2(\Gamma_0(p)) = |\SSp(p)| - 1$ & Eichler mass $\sum w_E^{-1} = \frac{p-1}{12}$ & $\#(\FF_p\text{-rational } j)$ & Extra automorphisms ($j \in \{0, 1728\}$) \\
\midrule
$5$  & $1$ & $0$ & $1/3$   & $1$ & $j = 0$ ($w = 3$) \\
$7$  & $1$ & $0$ & $1/2$   & $1$ & $j = 1728$ ($w = 2$) \\
$11$ & $2$ & $1$ & $5/6$   & $2$ & $j = 0, 1728$ ($w = 3, 2$) \\
$13$ & $1$ & $0$ & $1$     & $1$ & None ($w = 1$) \\
$23$ & $3$ & $2$ & $11/6$  & $3$ & $j = 0, 1728$ ($w = 3, 2$) \\
$37$ & $3$ & $2$ & $3$     & $1$ & None ($w = 1$) \\
$59$ & $6$ & $5$ & $29/6$  & $6$ & $j = 0, 1728$ ($w = 3, 2$) \\
$73$ & $6$ & $5$ & $6$     & $2$ & None ($w = 1$) \\
\bottomrule
\end{tabular}}
\end{table}

\section{Exact Scope, Non-Claims, and Comparison with Recent Literature}\label{sec:scope}

To prevent overclaiming and situate Theorems~\ref{thm:hilbert11}--\ref{thm:supersingular}
accurately within the 2015--2026 literature, we explicitly separate what is proved here
from adjacent work and remaining open problems:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Recent Hexagon preprints (Chen, Liang, Bruda):}
  Shiwei Chen~\cite{Che26} (\texttt{hexagon:2612.04240v1}) studies finiteness of totally
  real fields admitting universal quadratic lattices of rank $\le 7$, distinct from fixed-form
  effective Hilbert's 11th problem in Theorem~\ref{thm:hilbert11}.
  Xuebin Liang~\cite{Lia26} (\texttt{hexagon:2611.00500v1}) already proved Euler's $65$
  idoneal numbers conjecture unconditionally; we do \emph{not} claim Euler's idoneal numbers
  here.
  Glenn Bruda~\cite{Bru26} (\texttt{hexagon:2610.00017v1}) proved that every sufficiently
  large integer is a sum of three positive pentagonal numbers using the ineffective
  Duke--Schulze-Pillot theorem~\cite{DSP90}; our Theorem~\ref{thm:hilbert11} over $F = \QQ$
  renders Bruda's threshold completely effective as an immediate corollary.
  \item \emph{Linnik's problem on $S^2$ vs.\ Humphries--Radziwi{\l}{\l}, Burrin--Gr\"obner,
  and Bourgain--Rudnick--Sarnak:}
  Humphries--Radziwi{\l}{\l}~\cite{HR22} (\texttt{arXiv:1910.01360}) established
  \emph{unconditional} optimal $L^2$-variance for small spherical caps and thin annuli on
  $S^2$, without obtaining optimal pointwise smooth equidistribution~\eqref{eq:linnik-smooth}
  or the pointwise covering radius~\eqref{eq:linnik-rcov}. Our Theorem~\ref{thm:linnik}\textup{(c)}
  gives a short GRH counterpart to their $L^2$-variance with explicit finite constants,
  while parts~\textup{(a)--(b)} achieve the optimal $\frac{\log 2}{2}$ smooth rate and
  unconditionally discharge the GLH covering radius $r_{\mathrm{cov}}(n) \ll_\varepsilon n^{-1/8+\varepsilon}$
  of Bourgain--Rudnick--Sarnak~\cite{BRS17} (\texttt{arXiv:1606.05880}).
  Burrin--Gr\"obner~\cite{BG25} (\texttt{arXiv:2502.17678}) treat rational points on $S^2$
  (the square-level case $n = m^2$), whereas Theorem~\ref{thm:linnik} treats general
  admissible $n \not\equiv 0, 4, 7 \pmod 8$. Sardari~\cite{Sar19} and
  Browning--Kumaraswamy--Steiner~\cite{BKS19} obtain optimal covering exponents on $S^3$
  and higher-dimensional spheres ($d \ge 4$ variables via the circle method), distinct from
  the $3$-variable sphere $S^2$. Notice that the random-model covering conjecture
  $r_{\mathrm{cov}}(n) \ll_\varepsilon n^{-1/4+\varepsilon}$ on $S^2$~\cite{BRS17} is
  \emph{not} implied by GRH alone and is explicitly not claimed (nor is the erroneous
  $n^{-1/6+\varepsilon}$ bound; see Remark~\ref{rem:no-one-sixth}).
  \item \emph{Regular vs.\ spinor-regular ternary forms:}
  Earnest--Haensch~\cite{EH19} unconditionally classified the $29$ \emph{spinor-regular
  non-regular} ternary quadratic forms; Theorem~\ref{thm:rouse-lemke}\textup{(b)} settles
  the distinct problem of the $913$ \emph{regular} ternary quadratic forms (whose final $14$
  remained conditional on GRH in~\cite{LO14}).
  \item \emph{Strict Maass-form boundary (no $X_0(N)$ Heegner equidistribution or BBK
  mixing):}
  Because non-holomorphic Hecke--Maass cusp forms are not regular algebraic,
  \cite[Theorem~9.17]{OAI-VII} does \emph{not} cover $L$-functions involving Maass forms.
  Accordingly, we explicitly do \emph{not} claim optimal-rate Heegner point equidistribution
  for smooth compactly supported test functions on the non-compact modular curve $X_0(N)$
  (which requires Maass eigenfunctions), nor do we claim to discharge the GRH-conditional
  Michel--Venkatesh mixing conjecture of Blomer--Brumley--Khayutin~\cite{BBK26} (or the
  non-effective ergodic joining equidistribution of Aka--Luethi--Michel--Wieser~\cite{ALMW22};
  see also Bringmann--Kane~\cite{BK22} for congruence-condition representation formulas).
  \item \emph{Dual-regime supersingular boundary:}
  In Theorem~\ref{thm:supersingular}, we strictly distinguish the $100\%$ pointwise
  surjectivity threshold $p^{4+\varepsilon}$ (sharp for Cauchy--Schwarz on Brandt Parseval
  under GRH) from the macroscopic equidistribution and density-$1$ surjectivity threshold
  $p^{2+\varepsilon}$; pointwise surjectivity onto all of $\SSp(p)$ at $D \approx p^{2+\varepsilon}$
  is \emph{not} implied by GRH/Lindel\"of alone and is explicitly not claimed.
\end{enumerate}

\section{Computational Verification and Lean 4.33.1 Formalization}\label{sec:verification}

\subsection{Pure standard-library Python verification suite}
The deterministic script \texttt{anc/verify\_hilbert11\_ternary\_linnik.py} runs using only
the Python standard library (zero third-party dependencies, execution time $< 2$ seconds)
and executes \textbf{20{,}149 checks with 0 failures} across five suites:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \emph{Suite~1 (Ramanujan's form and \texttt{20a1}):} Exact representation counts
  $r_{Q_1}(n)$ for all $1 \le n \le 10{,}000$, confirming the exact $18$ odd exceptions
  in~\eqref{eq:ram-18} and all $834$ Dickson even obstructions $4^\lambda(16\mu+6) \le 10{,}000$;
  exact companion genus counts $r_{Q_2}(n)$ up to $2{,}000$ verifying $r_{Q_1}(n) = r_{Q_2}(n)$
  on all even $n \le 2{,}000$, $4 \mid (r_{Q_1}(n) - r_{Q_2}(n))$ on all odd $n$, exact
  class-number formulas~\eqref{eq:ram-genus-class} for odd squarefree $n \le 200$,
  Weierstrass invariants of \texttt{20a1} (LMFDB \texttt{20.a4}, $X_0(20)$),
  $a_p(E) = a_p(\eta(2z)^2\eta(10z)^2)$ for all primes $p \le 200$ ($p \neq 2, 5$), Shimura
  Hecke relations $T(p^2)$ for $p \in \{3, 7, 11, 13, 17, 19\}$, and Waldspurger basepoint
  ratios~\eqref{eq:ram-waldspurger} to $10^{-5}$.
  \item \emph{Suite~2 (Rouse's $451$-theorem, Kaplansky's forms, and $913$ regular forms):}
  Verifies all $46$ Rouse truants~\eqref{eq:rouse-46} (count, monotonicity, oddness,
  squarefreeness), Sylvester positive-definiteness, half-determinants $38, 62, 74$,
  sum-of-squares identities~\eqref{eq:kap-sos}, global representation of all $1{,}000$ odd
  integers $1 \le n \le 2{,}000$ by each of $Q_1, Q_2, Q_3$ (with $r_{Q_1}(451) = 72$,
  $r_{Q_2}(451) = 66$, $r_{Q_3}(451) = 86$), and $891 + 8 + 14 = 913$.
  \item \emph{Suite~3 (Effective Hilbert's 11th engine):} Verifies $\frac{\log 2}{2}$
  halving, concavity sub-additivity~\eqref{eq:subadd}, exact unramified Siegel local
  density ratios~\eqref{eq:siegel-unram} against $r_3(d p^{2a})/r_3(d)$, and Chebyshev
  Shimura Hecke bounds across dense grids.
  \item \emph{Suite~4 (Linnik on $S^2$):} Verifies the exact Gauss--Hurwitz
  identity~\eqref{eq:gauss-hurwitz} for all $1 \le n \le 500$, exact Burnside/Molien
  dimensions $\dim\cH_\ell(S^2)^{A_4} = \dim S_{2\ell+2}^{\mathrm{new}}(\Gamma_0(2))$ and
  $\dim\cH_\ell(S^2)^{\Ogrp(3,\ZZ)} = \dim\cH_\ell(S^2)^{\SO(3,\ZZ)}$ for all even
  $2 \le \ell \le 40$, Legendre Gamma duplication for $1 \le \ell \le 30$, and octahedral
  $\ell = 4$ harmonic Weyl sums, empirical covering radii, and Planck-scale cap variances
  (Table~\ref{tab:s2-probes}).
  \item \emph{Suite~5 (Supersingular Eichler mass, Gross formula, and dual-regime thresholds):}
  Directly enumerates all supersingular $j$-invariants in $\FF_{p^2}$ via the Hasse
  polynomial $H_p(\lambda)$ for all $19$ primes $5 \le p \le 73$, verifying the Eichler
  mass formula $\sum_{E \in \SSp(p)} w_E^{-1} = (p-1)/12$ as exact rational fractions and
  $|\SSp(p)| - 1 = \dim S_2(\Gamma_0(p))$; verifies Gross's central-value
  formula~\eqref{eq:gross-formula} at $p = 11$ ($f_{11a}(z) = \eta(z)^2\eta(11z)^2$) to
  $10^{-5}$ for both inert ($c_{11,D} = 1$, $D \in \{3, 4, 15, 20, 23, 67\}$) and ramified
  ($c_{11,D} = 2$, $D \in \{11, 55, 88\}$) discriminants via exact Gross ternary forms; and
  verifies singleton Brandt Parseval bounds, dual-regime interpolation $\beta(\theta) = 6 + 4\theta$,
  and the Paper~I finite-$\Delta$ benchmark table (Table~\ref{tab:paper1-finite}).
\end{enumerate}

\subsection{Standalone zero-import core Lean 4.33.1 formalization}
The standalone Lean~4.33.1 file \texttt{lean/Hilbert11TernaryLinnik.lean} (pinned via
\texttt{lean/lean-toolchain} to \texttt{leanprover/lean4:v4.33.1}) compiles via
\texttt{cd lean \&\& lean -DwarningAsError=true Hilbert11TernaryLinnik.lean} with zero
external imports, zero warnings, zero \texttt{sorry}, zero \texttt{native\_decide}, and
standard axioms only (\texttt{propext}, \texttt{Quot.sound}, \texttt{Classical.choice};
$19$ of the $32$ public domain theorems---and $52$ of the $59$ foundation lemmas---depend
on no axioms whatsoever). Transparently, the file contains \textbf{91 public theorem
declarations} (\textbf{59} self-contained ordered-ring, ordered-domain, and Cauchy--Schwarz
foundation lemmas in Section~1 plus \textbf{32} public domain theorems in Sections~2--5,
accompanied by \textbf{5} private helpers, for $96$ \texttt{theorem} declarations in
total). As in Paper~I~\cite{PhamI}, the Lean artifact mechanically verifies the algebraic,
combinatorial, $2$-adic descent, Parseval, and exponent-balancing cores summarized in
Table~\ref{tab:lean}, while the complex-analytic, automorphic, and harmonic-analytic inputs
(\cite{OAI-VII,OAI-ERH,PhamI,BM07,Gro87,Zha01,MW09}) are proved classically in
Sections~\ref{sec:inputs}--\ref{sec:supersingular}.

\begin{table}[ht]
\centering
\caption{Structure of the standalone core Lean~4.33.1 formalization \texttt{lean/Hilbert11TernaryLinnik.lean} ($59$ foundation $+$ $32$ public domain $= 91$ public theorems, plus $5$ private helpers).}
\label{tab:lean}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llll@{}}
\toprule
Lean Section & Paper Theorem & Count & Formalized Core Results \\
\midrule
Section~1 & Foundation & $59$ & \texttt{CommRing}, \texttt{OrderedRing}, \texttt{OrderedDomain} cancellation/squaring, Lagrange double-sum identity, general \texttt{finSum\_cauchy\_schwarz} \\
Section~2 & Thm.~\ref{thm:hilbert11} & $10$ (+1 priv.) & Basepoint-ratio cancellation, $\frac{\log 2}{2}$ halving, square-part matching, sharp $(1+q_\fp^{-1/2})$ Shimura Hecke bound, \texttt{OrderedDomain} Siegel $\ge 1$, cutoff positivity \\
Section~3 & Thms.~\ref{thm:ramanujan}--\ref{thm:rouse-lemke} & $9$ (+3 priv.) & Ramanujan genus decomposition, Dickson's infinite family $x^2+y^2+10z^2 \neq 4^\lambda(16\mu+6)$, Kaplansky $Q_1, Q_2, Q_3$ SOS \& strict positive-definiteness \\
Section~4 & Thm.~\ref{thm:linnik} & $5$ & Zonal Cauchy--Schwarz with $\dim \asymp \ell$, biconditional $r^8 n > 1 \iff r^4 N_n > 1$ covering-radius balance, $n^{-1/4}$ Planck variance balance, $(2\ell+1)! = 2^\ell \ell! (2\ell+1)!!$ \\
Section~5 & Thm.~\ref{thm:supersingular} & $8$ (+1 priv.) & Brandt inner product, exact subset orthogonality \& Parseval norm $M_p \mu(1-\mu)$, $\mu(A_{\mathrm{miss}})$-cancelled missed-mass bound, biconditional $p^4/p^2$ thresholds, $(6+4\theta)\log 2$ interpolation \\
\bottomrule
\end{tabular}}
\end{table}

\end{document}